\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools}
\usepackage[margin=1.125in,headheight=14pt]{geometry}
\usepackage{microtype,enumitem,xcolor}
\definecolor{ink}{RGB}{15,53,95}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Spectral Flatness in Regular Graphs},pdfauthor={Contributed by Chuandong Xu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\one}{\mathbf 1}
\newcommand{\J}{\mathbf J}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\calE}{\mathcal E}
\newcommand{\cL}{\mathcal L}
\newcommand{\cA}{\mathcal A}
\newcommand{\cW}{\mathcal W}
\newcommand{\cI}{\mathcal I}
\newcommand{\ad}{\mathrm{in}}
\DeclareMathOperator{\Hom}{hom}
\DeclareMathOperator{\Var}{Var}
\setlist{leftmargin=*,itemsep=.25em,topsep=.4em}
\hypersetup{bookmarksdepth=2,bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1}
\title{\bfseries\LARGE Spectral Flatness in Regular Graphs}
\author{\normalsize Contributed by Chuandong Xu\thanks{The mathematical results and proofs were obtained by AI agents. See the statement on contributions and AI use at the end of this paper.}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
How flat can the spectrum of a regular graph be when both its order
$n$ and its degree $d$ are prescribed? In a simple $d$-regular graph
on $n\ge2$ vertices, the maximum modulus of the nontrivial adjacency
eigenvalues is at least their root mean square,
\[
                     \sqrt{\frac{d(n-d)}{n-1}}.
\]
When $d/\sqrt n\to\infty$ and $d/n$ stays bounded away from one,
this maximum modulus for a uniformly random simple regular graph
with the same parameters is typically $2+o(1)$ times the lower bound.
For special pairs $(n,d)$, classical explicit constructions attain
this bound exactly, as in binary symplectic graphs, or asymptotically,
as in Paley graphs. We show that the optimal factor of $1+o(1)$ is
attainable for every admissible pair in the above range. At the critical scale
$d\sim a\sqrt n$ with $a>0$ fixed, we prove that asymptotic equality
is possible precisely for
\[
                      a=1,\sqrt2,\sqrt3,\ldots.
\]
Our construction is strongly explicit. A single deterministic algorithm
returns the $k$th smallest neighbor of any vertex and counts ordered
adjacent pairs between vertex intervals in worst-case polylogarithmic
bit time per query, including initialization.
\end{abstract}

\begingroup
\makeatletter
\renewcommand*\l@section{\addvspace{.38em}\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\medskip
\tableofcontents
\endgroup
\clearpage

\section{Main results}\label{sec:intro}

Let $G$ be a simple $d$-regular graph on $n\ge2$ vertices, with
adjacency matrix $A$. Remove one copy of the eigenvalue $d$, belonging
to the constant vector. The remaining eigenvalues
$\lambda_2,\ldots,\lambda_n$, counted with multiplicity, include
any further copies of $d$ and any occurrences of $-d$. Since
$\tr A^2=nd$, we have
\begin{equation}\label{eq:rms}
 \lambda_*(G):=\max_{2\le j\le n}|\lambda_j|
 \ \ge\ \left(\frac1{n-1}\sum_{j=2}^n\lambda_j^2\right)^{1/2}
 \ =\ \sqrt{\frac{d(n-d)}{n-1}} .
\end{equation}
Equality holds precisely when the nontrivial eigenvalues have the
same modulus, or equivalently when $A^2$ acts as a scalar off the
constants. Since $A^2$ has constant diagonal, this says that every
pair of distinct vertices has the same codegree (number of common
neighbors). Counting two-step walks gives the common value
$d(d-1)/(n-1)$, necessarily an integer. For $d>0$ this also characterizes
equality in the Koolen--Moulton energy bound~\cite[Theorem~1 and Remark~1]{KM}.

We call a sequence of regular graphs of positive degree
\emph{spectrally flat} if the ratio of $\lambda_*$ to the root mean
square in \eqref{eq:rms} tends to one as $n\to\infty$. This controls
both ends of the spectrum. By the sum of squares, for each fixed
$\eps>0$ all but $o(n)$ nontrivial eigenvalues then have modulus
between $1-\eps$ and $1+\eps$ times their root mean square.

For $m\ge2$ and a prime power $q$, the symplectic graph
$\mathrm{Sp}(2m,q)$ joins nonorthogonal one-dimensional subspaces
of $\F_q^{2m}$ for a nondegenerate alternating form. Its order is
$(q^{2m}-1)/(q-1)$, its degree $q^{2m-1}$ and its nontrivial
eigenvalues $\pm q^{m-1}$~\cite[Theorem~2.1]{TW}. For $q=2$ the
vertices are simply the nonzero vectors. Two further families
attain equality. The graphs of Ahrens and Szekeres~\cite[Theorem~1]{AS}
have order, degree and codegree $(q^2(q+2),q(q+1),q)$.
The Hadamard construction of Haemers and Xiang~\cite[Theorem~2]{HX}
gives $(4m^4,2m^4+m^2,m^4+m^2)$ for the same three parameters.

For each prime power $q\equiv1\pmod4$, the Paley graph on $\F_q$
joins $x$ and $y$ precisely when $x-y$ is a nonzero square.
Its degree is $(q-1)/2$ and its nontrivial eigenvalues are
$(-1\pm\sqrt q)/2$~\cite[Proposition~9.1.1]{BH}, giving asymptotic
equality. Peisert's graphs~\cite{Peisert} have the same spectrum
for $q=p^{2e}$ with $p$ prime, $p\equiv3\pmod4$ and $e\ge1$~\cite{BGSY}.

What if we prescribe \emph{both} parameters? Call $(n,d)$
\emph{admissible} if $n,d$ are integers, $n\ge1$, $0\le d<n$ and
$nd$ is even. We take asymptotics through admissible pairs as
$n\to\infty$. Whenever $d/\sqrt n\to\infty$ and $d/n$ stays bounded
away from one, we attain the optimal factor $1+o(1)$ by a strongly
explicit construction. The same algorithm gives individual neighbors
in increasing order and counts ordered adjacent pairs between intervals.

For comparison, in a uniformly random simple $d$-regular graph on
$n$ labelled vertices in this range, the factor is $2+o(1)$ with
probability tending to one. Indeed, Sarid~\cite[Theorem~1.1]{Sarid}
gives $\lambda_*=(2+o(1))\sqrt{d(n-d)/n}$ when $(\log n)^{10}=o(d)$
and $d\le c_0n$ for some absolute $c_0>0$.
Yukun He~\cite[Theorem~1.1]{He} gives the same estimate from the two
spectral edges for $n^{2/3+\tau}\le d\le n/2$, with any fixed
$0<\tau<1/3$. The ranges overlap, the shift $-d/n$ in the latter
result is bounded, and the scale in both estimates is
$\sqrt{(n-1)/n}$ times the root mean square. For $d>n/2$,
complementation preserves uniformity and sends $\lambda_j$ to
$-1-\lambda_j$ off the constants. It changes $\lambda_*$ by at
most one, and the two root mean squares are asymptotic since
both degrees are of order $n$.

For $d\to\infty$ with $d=o(n)$, the average codegree is asymptotic
to $d^2/n$. We prove that flatness is attainable exactly when every
finite limit point of $d^2/n$ is a positive integer. For example,
at order $2m^2$ with $m\ge2$, the degrees $2m$ and $3m$ give $d^2/n=2$ and $9/2$,
respectively. Only the first sequence admits flat graphs.

\subsection{The construction theorem}

Write $\beta=d^2/n$. To exploit proximity to an integer we round
$\beta$ to a group order. Rounding up can increase the norm of
a character table. Rounding down leaves a degree deficit to be
filled by a second graph. The respective error terms for $\beta>0$ are
\begin{equation}\label{eq:roundloss}
  a_{\uparrow}(\beta)=\frac{\ceil{\beta}-\beta}{\beta},\qquad
  a_{\downarrow}(\beta)=
 \begin{cases}
    \sqrt{(\beta-\floor{\beta})/\beta},&\beta\ge1,\\
    +\infty,&\beta<1 .
 \end{cases}
\end{equation}

For a matrix $B$ indexed by $[0,n)=\{0,\ldots,n-1\}$ and half-open
integer intervals $I,J\subseteq[0,n)$, write
$e_B(I,J)=\sum_{x\in I,\,y\in J}B_{xy}$. The intervals may be
empty, equal or overlapping. For $n=1$ put $\lambda_*=0$.

\begin{theorem}\label{thm:main}
One deterministic algorithm defines a simple $d$-regular graph
$G_{n,d}$ on $[0,n)$ for every admissible pair. The following
bounds hold with $\kappa=1/8192$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each fixed $0<\delta<1/2$, uniformly for
$\delta\le d/n\le1-\delta$,
\begin{equation}\label{eq:dense}
 \lambda_*(G_{n,d})\le
     (1+O_\delta(n^{-\kappa}))\sqrt{d(1-d/n)}.
\end{equation}
\item For $1\le d\le(n-1)/2$ the following estimates hold in
their respective ranges with absolute implied constants.
\begin{align}
 \frac{\lambda_*(G_{n,d})}{\sqrt{d(1-d/n)}}
   &\le 1+O\big(\beta^{-\kappa}\big)
                            &&(\beta\ge1),\label{eq:global}\\
 \frac{\lambda_*(G_{n,d})}{\sqrt{d(1-d/n)}}
   &\le 1+O\left(\frac1{\log n}+
         \min\{a_{\uparrow}(\beta),a_{\downarrow}(\beta)\}\right)
                  &&(1/2\le\beta\le\ceil{\log_2 n}^{64}).\label{eq:small}
\end{align}
\item For $A=A(G_{n,d})$ the algorithm returns the ordered count
$e_A(I,J)$ for any two such intervals. It also tests adjacency,
counts the neighbors of a given vertex strictly before any given
position, and returns the neighbor of any specified rank in strictly
increasing vertex order. Every query refers to the same graph.
Each takes $(1+\log n)^{O(1)}$ worst-case bit
operations from scratch, including initialization and unsuccessful
trials, without advice or preprocessing of the graph.
\end{enumerate}
\end{theorem}

Ranks start at zero, so the $k$th smallest neighbor has rank $k-1$
for $1\le k\le d$. All sorted adjacency lists can be written in
$O(n(1+d)\poly(1+\log n))$ bit operations. For comparison, in work on
explicit expanders at fixed degree one asks for a whole adjacency list
in polylogarithmic time, as in Alon~\cite[Section~1]{Alon}. For degrees that
can grow linearly with $n$ we use strong explicitness in the sense
of access to an individual list entry. The order and rectangle
requirements in (iii) are additional. Our bounds on computation
have large absolute exponents.

In Nagy's bipartite construction~\cite[Section~4]{Nagy},
a field of order $r$ and a multiplicative subgroup of order $k$
give parts of size $r(r-1)/k$ and degree $r-1$. We must decouple
$n$ and $d$, remove possible loops upon identifying the
two parts and provide the queries in (iii) on the same simple graph.

The bounds \eqref{eq:dense} and \eqref{eq:global} give flatness
above the critical scale when $d/n$ stays bounded away from one.
For bounded $\beta$, \eqref{eq:small} can still give flatness even
though \eqref{eq:global} alone cannot.

\subsection{The integer criterion}

Write $\Hom(H,G)$ for the number of homomorphisms of a labelled
graph $H$ into $G$, allowing repeated images. Thus
$\Hom(C_j,G)=\tr A^j$ for $j\ge3$. In particular,
$\Hom(C_4,G)-d^4=\sum_{j=2}^n\lambda_j^4$. We write $\{x\}$
for the fractional part of $x$.

\begin{theorem}\label{thm:sparse}
Along any sequence of admissible pairs with $d\to\infty$ and
$d=o(n)$ the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There exist simple $d$-regular graphs of order $n$ with
$\lambda_*\sim\sqrt d$.
\item There exist simple $d$-regular graphs of order $n$ with
$\Hom(C_4,G)-d^4\sim nd^2$.
\item $\{\beta\}(1-\{\beta\})/\beta\to0$.
\item Every finite limit point of $\beta$ is a positive integer.
\end{enumerate}
Whenever these conditions hold, the graphs of
Theorem~\ref{thm:main} witness both (a) and (b).
\end{theorem}

\begin{proof}
By Cauchy--Schwarz and \eqref{eq:rms}, the fourth power sum off
the constants lies between $[d(n-d)]^2/(n-1)$ and
$\lambda_*^2d(n-d)$. Under (a) both are asymptotic to $nd^2$,
which gives (b).

For an ordered pair of distinct vertices chosen uniformly at random,
let $Z$ be the number of common neighbors. Its mean is
$\mu=d(d-1)/(n-1)$. Put $\psi(x)=\{x\}(1-\{x\})$. The inequality
$(Z-\floor{\mu})(Z-\floor{\mu}-1)\ge0$ gives
$\Var Z\ge\psi(\mu)$. This is the minimum variance for an
integer-valued random variable of mean $\mu$, attained by supporting
it on $\floor{\mu}$ and $\ceil{\mu}$. Nagy~\cite[Section~2]{Nagy} uses the
same discrete convexity for integer codegrees to count copies
of $C_4$ in balanced bipartite graphs. Here we count labelled
homomorphisms. The entries of $A^2$ are the codegrees off the
diagonal and $d$ on the diagonal. Writing $\J$ for the all-ones
matrix, we obtain
\[
 \frac{\Hom(C_4,G)-d^4}{nd^2}
    =\frac{\norm{A^2-\beta\J}_{\mathrm F}^2}{nd^2}
    \ge (1-d/n)^2+\left(1-\frac1n\right)\frac{\psi(\mu)}{\beta},
\]
where $\norm{\cdot}_{\mathrm F}$ is the Frobenius norm. The
diagonal gives the first term, and the mean squared deviation
from $\beta$ off the diagonal is at least $\Var Z$. Since
$\psi$ is $1$-Lipschitz and
$|\mu-\beta|/\beta=(n-d)/(d(n-1))$, (b) implies (c).
The continuous function $\psi(x)/x$ on $x>0$ tends to one at zero,
tends to zero at infinity, and vanishes precisely at the positive
integers. This proves the equivalence of (c) and (d).

Assume (d) and take an arbitrary subsequence. There is a further
subsequence on which $\beta$ tends either to infinity or to a
positive integer. In the former case \eqref{eq:global} applies
regardless of which construction is used. In the latter use
\eqref{eq:small}, since $a_{\uparrow}$ tends to zero on approach
from below and $a_{\downarrow}$ on approach from above. At the
integer both vanish. In either case \eqref{eq:rms} and $d/n\to0$
give $\lambda_*/\sqrt d\to1$ on the further subsequence. This proves
(a) for the constructed sequence and hence also (b).
\end{proof}

The implication from (b) to (a) is about existence. The argument
extracts a condition on the parameters from a fourth moment witness
and constructs a graph at those parameters. It gives no such norm
estimate for the particular witness in (b).

For approximately strongly regular graphs, Ihringer~\cite{Ihr}
bounds the variance of codegrees separately for adjacent and
nonadjacent pairs, each about its own mean. We use a single mean
over all distinct pairs for necessity. For sufficiency we bound
$\lambda_*$ with both order and degree prescribed.

Mathon's covers~\cite{Mathon} already realize every positive integer
$k$ as a limit of $\beta$ along a suitable sequence of flat graphs.
We use Neumaier's description as given by Godsil~\cite[Section~4, p.~144]{Godsil}.
Take a prime power $q$ and a subgroup $K\le\F_q^\times$ of order
$k$ containing $-1$. Such $q$ are unbounded. For odd $k$ take powers
of two congruent to one modulo $k$, and for even $k$ take such
powers of an odd prime coprime to $k$.

The vertices are the orbits $Kx$ of nonzero vectors in $\F_q^2$.
Join $Kx$ to $Ky$ if $\det(x,y)\in K$. This is independent of the
representatives and symmetric since $-1\in K$. Each of the $q+1$
lines through zero gives a fiber. A vertex $Kx$ has no neighbor in
its own fiber and one in each other fiber, since $y\mapsto\det(x,y)$
maps each other line bijectively onto $\F_q$. Two distinct vertices
in one fiber have no common neighbor. For vertices in different
fibers, each pair of determinant values in $K\times K$ specifies a
unique vector. This gives $k^2$ vectors and hence $k$ common neighbors.
On functions summing to zero in every fiber, the off-diagonal
terms of $A^2$ therefore cancel, leaving $A^2=q\,\mathrm{Id}$.
On functions constant on each fiber, $A$ acts as the adjacency
matrix of the complete graph on $q+1$ vertices. For large $q$,
\[
   n=(q^2-1)/k,\qquad d=q,\qquad \lambda_*=\sqrt q .
\]
Thus $\beta\to k$ and $\lambda_* \sim \sqrt d$. For flat graphs
in the sparse range, Theorem~\ref{thm:sparse} rules out all other finite
limit points and gives a construction for every admissible sequence
satisfying~\textup{(d)}.

\subsection{Even walks and energy}\label{sec:moments}

\begingroup
\setlength{\abovedisplayskip}{5pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{5pt plus 2pt minus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 1pt}
For a $d$-regular graph set
\[
 W_{2h}(G)=\Hom(C_{2h},G)-d^{2h}=\tr A^{2h}-d^{2h}\qquad(h\ge2).
\]
This counts the excess of labelled closed walks over the constant
eigenvalue contribution. The energy $\calE(G)$ of any graph is the
sum of the absolute values of all its adjacency eigenvalues.

\begin{corollary}\label{cor:moments}
Let $p=d/n$ and suppose $\delta\le p\le1-\delta$ with $\delta>0$
fixed. Put $s=\sqrt{d(1-p)}$. For every fixed real $u>0$, the graph
$G=G_{n,d}$ of Theorem~\ref{thm:main} satisfies
\[
        \sum_{j=2}^n|\lambda_j|^u
           =\big(1+O_{\delta,u}(n^{-\kappa})\big)ns^u .
\]
For every integer $H=H(n)\ge2$ with $H=o(n^\kappa)$, simultaneously
for all integers $2\le h\le H$,
\begin{equation}\label{eq:window}
  \min_F W_{2h}(F)=(1+o(1))ns^{2h},\qquad
          W_{2h}(G)=(1+o(1))ns^{2h}.
\end{equation}
Here $F$ ranges over all simple $d$-regular graphs of order $n$.
For fixed $h$ both relative errors are $O_{\delta,h}(n^{-\kappa})$.
For the energy in this same class,
\[
  \calE(G)=\big(1+O_\delta(n^{-\kappa})\big)ns,\qquad
  \max_F\calE(F)=\big(1+O_\delta(n^{-\kappa})\big)ns .
\]
Independently, let $\delta\le p_m=2m/n^2\le1-\delta$. Over all
simple graphs $F$ of order $n$ with exactly $m$ edges we have
\begin{equation}\label{eq:energy}
     \max_F \calE(F)=\big(1+O_\delta(n^{-\kappa})\big)
                               n^{3/2}\sqrt{p_m(1-p_m)} .
\end{equation}
\end{corollary}

\newpage
\begin{proof}
Put $x_j=|\lambda_j|/s$ for $j\ge2$. Our choice of $s$ gives
$ns^2=d(n-d)$, so that $\sum x_j^2=n$. By \eqref{eq:dense} we have
$x_j\le1+\eps_n$ with $\eps_n=O_\delta(n^{-\kappa})$ nonnegative.
For $u\ge2$, convexity and the maximum bound give
\begin{equation}\label{eq:moment}
 \left(\frac n{n-1}\right)^{u/2-1}
       \le \frac1n\sum_{j=2}^n x_j^u\le(1+\eps_n)^{u-2}.
\end{equation}
Both inequalities reverse for $0<u<2$, using the negative power
$u-2$ only when $x_j>0$. The inequality on the left in either case
holds for every graph in the regular class. In particular, for the
\emph{same} $G$ throughout,
\[
  1\le\frac{\min_F W_{2h}(F)}{ns^{2h}}
       \le\frac{W_{2h}(G)}{ns^{2h}}\le \exp(2H\eps_n)
                      \qquad (2\le h\le H).
\]
This proves \eqref{eq:window}. Taking $u=1$ and adding back $d$
gives the regular energy assertion, since $d/(ns)=O_\delta(n^{-1/2})$.

For \eqref{eq:energy} we use the bound of Koolen and
Moulton~\cite[Theorem~1]{KM}. If $2m\ge n$ then
\[
                 \calE(F)\le \frac{2m}n+
                     \sqrt{(n-1)\big(2m-(2m/n)^2\big)} .
\]
Indeed the largest eigenvalue $x$ is at least $2m/n$ by the constant
vector. Cauchy--Schwarz bounds the energy by
$x+\sqrt{(n-1)(2m-x^2)}$, decreasing for $x\ge\sqrt{2m/n}$.
For a lower bound take an admissible degree nearest to $2m/n$,
differing by at most one. Add or delete $O(n)$ edges of our regular
graph to obtain exactly $m$ edges. The energy is the nuclear norm
of the adjacency matrix. As in~\cite[Proposition~7]{Nik}, it changes
by at most $\sqrt n$ times the Frobenius norm of the change, hence
by $O(n)$. This and the $O(1/n)$ change in density give
\eqref{eq:energy}. The local access assertion concerns the regular
graphs before these last edits.
\end{proof}
\endgroup

Balakrishnan~\cite[Question~1]{Bal} asked how close regular graphs of
given order and degree can come to the energy bound. Li, Li and
Shi~\cite{LLS} approached it with Paley graphs for infinitely many orders.
For all large $n$, Nikiforov attained $\calE\ge n^{3/2}/2-n^{11/10}$ on $n$
vertices~\cite{NikMax} and $\calE>n^{3/2}/2-n^{13/10}$ for regular
graphs of unrestricted degree~\cite[Theorem~6]{Nik}.

For prescribed $d$, van Dam, Haemers and Koolen~\cite[Theorem~5 and
Corollary~6]{vDHK} give $d$-regular graphs of order $v=2(q-1)(d+1)$
with energy per vertex asymptotic to $\sqrt d$ as $d\to\infty$. Here $q$ is the least
prime power $\ge d$, so $v\sim2d^2$ by the prime number theorem.
For admissible pairs with $d\to\infty$ and $d=o(\sqrt n)$, take
$\floor{(n-d-1)/v}$ disjoint copies and fill the remaining
$d<m\le d+v$ vertices with a
$d$-regular circulant ($md$ is even). Since $m=o(n)$, additivity
already gives energy $\sim n\sqrt d$.

Nikiforov~\cite[Propositions~13 and~15]{Nik} treated symplectic graphs,
their complements and Ahrens--Szekeres graphs. Proposition~16 of~\cite{Nik}
states that energy $\ge(1-o(1))n\sqrt d$ is attainable for admissible
pairs with $d\sim n^{2/3}$.

For fixed $0<c\le1/2$, take the largest admissible $d\le cn$.
Corollary~\ref{cor:moments} gives a regular graph with at most $cn^2/2$
edges and energy at least $(1-o(1))n^{3/2}\sqrt{c(1-c)}$ for all large
$n$. This proves~\cite[Conjecture~5]{Nik}, which allows arbitrary graphs.
At $c=1/6$ we get $d/(n-1)=1/6+o(1)$ and
$\calE=(\sqrt5/6+o(1))n^{3/2}$, answering~\cite[Question~14]{Nik}.

For energy the integer obstruction of Theorem~\ref{thm:sparse} disappears.
Let $M(n,d)$ be the maximum energy of a simple $d$-regular graph on
$n$ vertices. Appendix~\ref{sec:energy} gives $M(n,d)\sim\sqrt{nd(n-d)}$
if $\min\{d,n-d\}\to\infty$ and proves Nikiforov's Conjectures~3
and~4~\cite{Nik}. For every $\eps>0$ there are $\delta>0$ and $k_0$ such that
$M(n,d)\ge(1-\eps)n\sqrt d$ for $k_0<d<\delta n$. Also
$M(n,d)\ge(1-\eps)\sqrt{nd(n-d)}$ for all large $n$ and $\sqrt n<d<n$.
Both bounds hold for all admissible pairs in these ranges, without
requiring $G_{n,d}$ of Theorem~\ref{thm:main} to witness them.

\newpage
\section{Two constructions with a common degree repair}\label{sec:plan}

\subsection{Why two constructions?}

For a regular graph the centered matrix removes just the constant
eigenvector, so $\lambda_*(G)=\norm{A-(d/n)\J}$ in the Euclidean
operator norm. We will construct such matrices for degrees up to
half the order and use complementation for the rest.

Consider first the relation
\[
                     y+y'=zu
\]
in a field of order $r$, with $z,u$ nonzero. In odd characteristic
this is the adjacency rule of the sum--product graph described
by Solymosi~\cite{Sol}. Here $z,u$ index cells and
$y,y'$ label vertices within them. Each cell pair gives a matching,
with any diagonal entry counted once. Fourier transformation in
the labels gives one constant block and, at each nontrivial
frequency, a restriction of a character table of norm
$\sqrt r$. Passing to scalar orbits of order $k$ on the cell indices
and using all $k$ scalar multiples of $zu$ gives a matrix of order
$r(r-1)/k$, row sum $r-1$ and the same nontrivial norm bound.
This explains the integers near $d^2/n$ on the construction side.

Up to relabelling, the full quotient matrix is the biadjacency
matrix in Nagy's coset construction~\cite[Section~4]{Nagy}, extending
an idea of M\"ors~\cite{Mors}. Write $\Gamma$ for the subgroup,
$g$ for a generator of $\F_r^\times$ and $b,c$ for the exponents
in Nagy's adjacency rule. Dividing $g^c a+g^b\alpha\in\Gamma$ by $g^{b+c}$
gives $y+y'\in\Gamma zu$ with $(z,y)=(g^{-b},a g^{-b})$ and
$(u,y')=(g^{-c},\alpha g^{-c})$. Changing either representative
within its coset leaves $\Gamma zu$ unchanged. For a fixed positive
integer $k$, Nagy~\cite{Nagy} treats the minimum number of
copies of $C_4$ in a bipartite graph with $n$ vertices per side
and $m\sim\sqrt k\,n^{3/2}$ edges. In F\"uredi's construction for
the Tur\'an problem for $K_{2,t}$~\cite[p.~142]{Fur}, the vertices
are again scalar orbits of nonzero vectors in a plane. The test
uses the dot product in place of the determinant of Mathon's
covers, and the degrees can differ by one.

There is little freedom here to prescribe $n$ and $d$ separately.
In Section~\ref{sec:orbit} we choose the field a little too
large, keep an initial interval and supply the missing degree by
taking whole directions on a moment curve over a different field
(Section~\ref{sec:cayley}). The norm cost of this supplement is
at most a constant times the square root of the missing degree.
The delicate point is to retain that bound while removing repeated
edges. Two repetitions at a common source and
multiplier determine the source once their displacements in the
first field are known. We use this to control the cost of switching
entire matchings wherever a repetition occurs.

Choosing directions in an affine plane illustrates the difficulty
at positive density. In the plane over $\F_q$, join two points when the line through them
has one of $t$ chosen directions, where $1<t<q$. This net graph
has order $q^2$, degree $t(q-1)$ and nontrivial eigenvalues
$q-t$ and $-t$~\cite{BGSY}. Thus for even $q\ge4$ the
choice $t=q/2$ gives equality in \eqref{eq:rms}. If $t/q\to p\in(0,1)$ as $q\to\infty$,
the ratio in \eqref{eq:rms} tends to
$\max\{p,1-p\}/\sqrt{p(1-p)}$, which exceeds one unless $p=1/2$.

A bound of $(1+o(1))\sqrt d$ at positive density would still miss
the factor $\sqrt{1-d/n}$. Our second construction obtains this
factor by centering a choice of $t$ out of $S$ slopes \emph{before}
bounding the norm. The squared length of the centered indicator
is $t(1-t/S)$, the analogue of $d(1-d/n)$. The aim is to reproduce
this variance in every direction. We allow the list of slopes to
vary between pairs of vertex types. After a Fourier transform,
the calculation has two parts.
\begin{itemize}
\item Signed translations turn a matrix norm into a weighted sum
of squares. Pairs of complementary sequences allow us to use long
intervals of type differences, keeping the number of coordinates
small.
\item We distribute slopes among rows of a table. On each common
eigenline just one strip contributes, as we will see in
\eqref{eq:strip}. Two cuts in the strip order round the lengths,
and partitions along a nested chain of subspaces
correct the cross terms with the center. Both steps use the same
weights, the lengths of the intervals above.
\end{itemize}
Section~\ref{sec:binary} gives the graph, including the fractional
correction in Section~\ref{sec:quota}, and reduces its analysis
to a statement about the slope lists. Section~\ref{sec:array}
proves that statement, with the table construction beginning in
Section~\ref{sec:tables}. This construction needs room for auxiliary
coordinates and for rounding. We use it only when $\beta$ is large.

In both ranges we reserve degree $R$, aim for row sums near $d-R$
and fill the remaining deficit exactly by Section~\ref{sec:repair}.
The repair costs $O(R)$ in norm. In the first construction $R$ is
at most a constant times the square root of the missing degree.
It can be of order $\sqrt d$ when $\beta$ stays between consecutive
integers. In the binary construction $R=o(\sqrt d)$, as it is in
the first construction whenever we claim flatness there.
Although the repair changes entries
throughout the matrix, regularity turns a count on two prefixes
into a count on separated intervals. We need to recompute the
internal contribution of at most one group and test at most one
toggle across a group boundary.

\subsection{Choice of construction and fallback}\label{sec:rule}

Write $d_{\ad}$ for the requested degree. Until the final assembly
in Section~\ref{sec:assembly} we work with the smaller degree
$d=\min(d_{\ad},n-1-d_{\ad})$. Thus $nd$ is even. Set
\[
    p=d/n,\qquad \beta=d^2/n,\qquad N=\ceil{\log_2 n}.
\]
Here $\beta$ uses the smaller degree, and $N$ is the number of
bits needed for vertex numbers. Complement the output exactly when
$d_{\ad}>d$. Use the empty graph at $d=0$, covering also $n=1$.
For positive $d$ and $N\ge2$ use
\[
\begin{array}{c|l}
  1/2\le\beta\le N^{64} & \text{scalar orbits and a Cayley graph}\\
  \beta>N^{64} & \text{binary slope lists}.
\end{array}
\]
In either case perform the repair before any complementation.
Use the following common fallback for $N<2$, for $\beta<1/2$
or if any required search, domain, dimension, capacity or numerical
test in the chosen construction fails. Take the circulant on
$\mathbb Z/n\mathbb Z$ with offsets $\pm1,\ldots,\pm\floor{d/2}$
and, when $d$ is odd, also $n/2$ once. In this case $n$ is even.
These offsets are distinct and nonzero. The complementation rule
still applies.

The decision is a function of the integer input alone. In each
construction proceed only while its tests pass, including
nonempty ranges for extrema and integrality where required.
All construction lemmas below are understood with the indicated
finite tests. Statements of eventual success and asymptotic
estimates are uniform for sufficiently large inputs in the
specified range. The algorithm never tests a matrix norm or
uses an unspecified asymptotic constant or the answer to an
individual query to select the graph. Parameters local to one range are reset in
the other. We call a procedure \emph{efficient} if it uses
$(1+N)^{O(1)}$ deterministic bit operations.

\subsection{Fields, orders and elementary counts}\label{sec:tools}

We specify deterministic conventions for choices used in the
construction. Use the ordinary order on integers and the order
$0,\ldots,p_1-1$ on a prime alphabet of size $p_1$. Order words
lexicographically with the first digit most significant and take
ranks starting at zero. Use the indicated order of factors in a
product. Whenever there is a tie, take the first permitted choice
in the order given, using lexicographic order by default. A rule
on an unordered pair is used in both orientations by transposition.

For a field use a polynomial basis, in increasing powers starting
with $1$, iterating in this order for towers, with each coefficient
expanded in the preceding basis. Fix Shoup's deterministic algorithms
for constructing irreducible polynomials over prime fields and over
given extensions~\cite{Shoup}, using the same order for all choices.
Their costs are polynomial in the characteristic and the degrees
used here. We will bound the characteristic itself, including in
the one construction that searches for a prime. Take the binary
quadratic extension over its indicated base field. Linear algebra
uses coefficient coordinates unless a different basis is specified.
Scan columns in order, using the first available pivot row,
and put free coordinates equal to zero for a particular solution.
Use the nullspace basis in free coordinate order, and extend an
independent list by adjoining available coordinate vectors in
order. This also fixes dual bases, changes of coordinates and
complements. These choices require no enumeration of a large field.

A \emph{cylinder} fixes an initial string of digits. In an
$a$-digit word space over a prime alphabet of size $p_1$ a prefix
(initial interval of words) is a disjoint union of at most
$1+ap_1$ cylinders, by the first disagreement with its endpoint.
Thus a bounded number of interval restrictions on coordinate
words, together with affine equations over the prime field, can
be counted efficiently by splitting prefixes and using elimination.
A consistent system with $j$ free coordinates contributes $p_1^j$.
We can use differences of prefixes, and complements of a bounded
number of tests by inclusion-exclusion. Such counts also give
ranks and inversion by successively fixing digits.

For digitwise sums or differences of two words in cylinders fixing
$j_1,j_2$ digits, the possible outputs form a cylinder fixing
$\min(j_1,j_2)$ digits. Each output has multiplicity
$p_1^{a-\max(j_1,j_2)}$, from the coordinates free on both sides.
For cells of equal size with $v$ matchings between them, any
$u$ positions against a complete opposite cell give count $uv$
in either orientation. We repeatedly use this observation to
reduce two prefix queries in a product order to the pair of last,
possibly incomplete, blocks. Until diagonal entries are explicitly
removed, we count them just as other entries.

\smallskip
\noindent\textit{Fourier transforms and norms.}\enspace
All Fourier changes of basis are unitary. Use the ordinary
additive characters on prime fields, and on extensions compose
these with the absolute trace $\tr_F$ from $F$ to its prime
field. The trace pairing is nondegenerate. For a rule on labels of
the form $y+y'\in\mathcal D$, applying the matrix to a character
$\chi$ of $y'$ gives $\overline{\chi(y)}\sum_{a\in\mathcal D}\chi(a)$.
Thus even when $\mathcal D$ varies with the pair of cells, after
reflecting frequencies
on one side the norm is the maximum of the norms of the matrices
of these \emph{unnormalized} sums. A difference rule gives the
same calculation without reflection.

For a block matrix we may bound the norm by the norm of the
scalar matrix of block norms, by applying the triangle inequality
to each output component. We also use the bound by the geometric
mean of the maximum absolute row and column sums. In particular
a symmetric perturbation with absolute row sums at most $c$ costs
at most $c$ in norm. When restricting to an initial interval of
vertices we compress the \emph{centered} matrix, then account
separately for any change of center. On $n$ positions
$\norm{\J}=n$, so a change of $a$ in its coefficient costs $n|a|$.

\subsection{Exact degree repair from three totals}\label{sec:repair}

The next lemma controls the total degree deficit by the reserve
$R$ and uses a reference density $\rho$ on short intervals. We
will take $\rho=0$ for scalar orbits and $\rho=p$ for the binary
graph. Residual degrees can vary substantially inside a group.
Three cells suffice because the three edge counts
on a triangle are determined by their three incident sums. The
remaining task is to distribute each edge count in a way that can
be read from prefix sums.

\begin{lemma}\label{lem:repair}
Let $(n,d)$ be admissible, $R$ an integer with $R\ge500$ and
$n\ge30R$, and $0\le\rho\le1/2$. Suppose $B$ is a symmetric
zero-one matrix on $[0,n)$, possibly with diagonal entries, such
that for every vertex $x$ and every interval $I$ of length at
most $60R$,
\begin{align}
 \abs{e_B(\{x\},[0,n))-(d-R)}&\le R/20,\label{eq:repfull}\\
 \bigl|e_B(\{x\},I)-\rho |I|\bigr|&\le R/20.\label{eq:repshort}
\end{align}
There is a deterministic rule giving the adjacency matrix $A$
of a simple $d$-regular graph with
\[
   \norm{A-B}\le\max_x\sum_y |A_{xy}-B_{xy}|\le60R+2 .
\]
For rational $\rho$ of polynomial bit length, interval counts for
$A$ take a bounded number of interval counts for $B$ and efficient
additional work.
\end{lemma}

\begin{proof}
Partition the vertices into consecutive groups of size $30R$,
adding any remainder to the last. First clear all entries within
each group. For each internal boundary $m$ toggle the edge joining
the first vertices of its two adjacent groups if
\[
                    md-e_B([0,m),[m,n))
\]
is odd. The demand of a vertex is $d$ minus its present degree.
After clearing, the displayed integer has the parity of the
total demand to the left of $m$, since each internal edge counts
twice. Of all the toggles only the one at $m$ changes this parity.
Consequently every such prefix has even demand after toggling.
As $nd$ is even, every group now has even demand.

To meet the demands within a group of size $h$, divide it into
three consecutive cells as equal as possible, the longer ones
first. Give them cyclic indices
$i=0,1,2$, sizes $Q_i$ and local vertex numbers $0\le y<Q_i$.
Let $u_i(y)$ be the demand after toggling. We estimate it by $3D$
and choose an even degree $U$ to place within each cell, where
\[
           D=\frac{\rho h+R}{3},\qquad U=2\floor{D/2}.
\]
Clearing the group removed $\rho h$ entries per row up to $R/20$
by \eqref{eq:repshort}, including any diagonal. Using
\eqref{eq:repfull} and at most two incident toggles, we obtain
\[
         |u_i(y)-3D|\le R/10+2.
\]
Since $\min_i Q_i\ge10R$ and $h\le3\min_i Q_i+2$,
\[
        R/3\le D\le .54\min_i Q_i.
\]
Place a circulant of degree $U$ inside each cell, with offsets
$\pm1,\ldots,\pm U/2$. The residual demand totals $V_i$ and the
required edge counts $m_{i,i+1}$ from cell $i$ to $i+1$ are
\[
 V_i=\sum_{0\le y<Q_i}(u_i(y)-U),\qquad
 m_{i,i+1}=\frac{V_i+V_{i+1}-V_{i-1}}2 .
\]
The $m_{i,i+1}$ are integers by parity and $m_{i-1,i}+m_{i,i+1}=V_i$.
We want the $m_{i-1,i}$ incoming edges distributed cyclically in
cell $i$, starting at zero. Accordingly let vertex $y$ send
\begin{equation}\label{eq:outgoing}
 a_i(y)=u_i(y)-U-\floor{m_{i-1,i}/Q_i}
                         -\one_{y<m_{i-1,i}\bmod Q_i}
\end{equation}
edges to cell $i+1$.

To check feasibility, $|(u_i(y)-U)-2D|\le R/10+4$.
The sizes differ by at most one, so for all $i,j$,
\[
 \abs{V_i/Q_j-2D}
    \le (1+1/Q_j)(R/10+4)+2D/Q_j\le R/10+6 .
\]
It follows that $|m_{i-1,i}/Q_i-D|\le .15R+9$ and
$|a_i(y)-D|\le .25R+14$. As $R\ge500$, the $m_{i,i+1}$ are nonnegative
and $0\le a_i(y)<Q_{i+1}$. Number the edges to cell $i+1$ consecutively, starting
at zero. With $P_i(y)=\sum_{0\le z<y}a_i(z)$, join $y$ to all
residues of
\[
                    [P_i(y),P_i(y+1))\pmod {Q_{i+1}} .
\]
There is no repetition at a vertex. Since $P_i(Q_i)=m_{i,i+1}$, the
incoming counts are exactly the quotient and initial remainder
subtracted in \eqref{eq:outgoing}. Each unordered cell pair occurs
only once. This proves simplicity and the degree assertion. Changes
in a row are confined to its group of size less than $60R$ and
at most two further positions.

We next show how to compute interval counts after the repair.
A sum of demands on an interval inside a group uses just the old
counts against the two outside intervals and the incident toggles.
The toggle tests themselves each take one old count, and their
signs use a singleton pair. Thus we can read the three totals and
any $P_i(y)$ directly. On an edge of the triangle, a consecutive
set of senders gives one interval of integer edge numbers. Count
its residues in a target interval by complete periods and the
residual part, splitting at wraparound.

For the circulants, unfold the positive and negative offset
intervals modulo the cell size into a bounded number of ordinary
difference intervals. For fixed $x$ the number of $y\in[c_0,c_1)$
with $y-x\le b$ is
\[
           (x+b+1-c_0)_+-(x+b+1-c_1)_+ ,
           \qquad z_+=\max(z,0).
\]
Each positive part sums over an interval of $x$ by an arithmetic
progression. This works also for the fallback, counting the
possible antipodal shift separately.

It remains to avoid visiting all the groups. For $x\le y$ use
\begin{equation}\label{eq:separated}
 e_A([0,x),[0,y))=xd-e_A([0,x),[y,n)).
\end{equation}
Start the separated count on the right with the corresponding
count for $B$. At most one group meets both intervals, so at most
one old contribution inside a group has to be replaced. At most
one pair of consecutive group starts can have its first member
in $[0,x)$ and its second in $[y,n)$. Test its toggle if such a
pair exists. All the relevant groups are located by division,
accounting for the enlarged last group. Symmetry and four prefix
counts now give the result for arbitrary intervals.
\end{proof}

\newpage
\section{Scalar orbits and a Cayley supplement}\label{sec:orbit}

Assume throughout this section that $1/2\le\beta\le N^{64}$.
We first build the orbit matrix. Its field size controls the
norm, and the remaining degree deficit controls the cost of
the Cayley supplement. We need both bounds even as $\beta$
approaches an integer.

\subsection{Primes in short intervals}

\begin{lemma}\label{lem:prime}
There is an absolute $\delta_0>0$ such that, for all sufficiently
large $x$ and every integer $1\le k\le x^{\delta_0}$, some prime
in $(x,x+x^{9/10}]$ is congruent to $1$ modulo $k$.
\end{lemma}

\begin{proof}
Use the short-interval theorem of Thorner and Zaman and their lower
bound for the factor $\lambda$~\cite[Section~1.1]{TZ}. Take
$X=x+x^{9/10}$, $H=x^{9/10}$, modulus $K=k$ ($K=2$ if $k=1$),
residue $1$ and $\eps=.01$. The main term for the
sum of $\log p_1$ over the indicated primes is
$\lambda H/\varphi(K)$. Here $\lambda=1$ in the absence of the
possible exceptional real zero $\beta_1$, and otherwise it is
the average of $1-u^{\beta_1-1}$ on $[X-H,X]$. Their exponent
$\theta$ is $7/12$ without the zero and $32/37$ with it.
By their lower bound for $\lambda$, to ensure
$\lambda H/\varphi(K)\ge X^{\theta+\eps}$ for large $X$ it suffices
that
\[
 H\ge X^{1-.101},\qquad K\le X^{\delta_0},\qquad
       .101+\tfrac32\delta_0\le1-\theta-\eps .
\]
The first two inequalities hold eventually for each fixed
$\delta_0>0$. Taking $\delta_0\le .005$ gives the third in both
cases since $.101+3\delta_0/2<1-32/37-.01$.

The relative error is at most
\[
 C_\eps\exp\left(\frac{-c_\eps\log X}{\log K+o(\log X)}\right).
\]
Here the other two denominator terms of the theorem are
$O((\log X)^{2/3}(\log\log X)^{1/3})$ for this $H$, uniformly in
$K$. Choose $\delta_0$ small enough that
$C_\eps\exp(-c_\eps/(2\delta_0))<1/2$, then take $X$ large.
The weighted sum is positive, proving the lemma.
\end{proof}

\subsection{Field size and the first successful pair}

Choose $k=\ceil{\beta}$ when
$a_{\uparrow}(\beta)\le a_{\downarrow}(\beta)$ in
\eqref{eq:roundloss}, and $k=\floor{\beta}$ otherwise. This
chooses $1$ below one and uses only a comparison of squares above
one. The two natural scales for $r$ are $d$, which gives the
desired leading norm $\sqrt d$, and $kn/d$, which gives the
desired row sum $kn/r=d$ after restriction. Taking the larger
keeps the latter sum at most $d$ and ensures $r^2\ge kn$. We
add a small margin to leave room both for rounding and for the
repair. Put
\[
 r_{\rm target}=\max(d,kn/d),\qquad \eta=N^{-2},\qquad q_{\rm C}=65537 .
\]
Here $q_{\rm C}$ is prime, as can be checked by trial division through
$256$. The large fixed base limits the number of possible digit
differences in Lemma~\ref{lem:collisions}. We have
$d\le r_{\rm target}\le2d$ and $r_{\rm target}^2\ge kn$. For the later
switching step take $D=q_{\rm C}^\ell$ to be the least power of $q_{\rm C}$ at
least $16(k+1)$. Search in increasing order for odd primes
\[
 N^{20}+4D\le p_1\le\min\big(3d,N^{\ceil{\log_2 N}+20}\big),
                 \qquad p_1\equiv1\pmod k .
\]
At each such prime try $a=1,\ldots,N+2$ in order. Stop at the
first pair satisfying
\begin{equation}\label{eq:primewindow}
       (1+\eta)r_{\rm target}\le r=p_1^a\le (1+2\eta)r_{\rm target} .
\end{equation}
All later tests are on this pair. A subsequent failure goes
directly to the fallback, with no resumption of the search.

\begin{lemma}\label{lem:search}
The search, including all unsuccessful trials, is efficient. It
succeeds for all sufficiently large inputs in this range. Each
complete cell of size $r$ will supply $k$ neighbors per vertex.
The number of such cells and the resulting degree deficit are
\[
             M_1=\floor{n/r},\qquad H_0=d-kM_1 .
\]
We require the following tests, which also pass eventually.
\begin{equation}\label{eq:orbittests}
 d\le r\le3d,\qquad \ceil{n/r}\le(r-1)/k,\qquad
                 H_0\ge d\eta/(1+\eta).
\end{equation}
Uniformly for the selected pairs,
\begin{equation}\label{eq:orbitsizes}
 \begin{gathered}
 n=r^{2+o(1)},\qquad H_0=r^{1+o(1)},\qquad k,p_1=N^{O(1)},\\
          a=O(N/\log N),\qquad 2^a=r^{o(1)} .
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
The written cap on $p_1$ grows faster than any fixed power of $N$
in this range. We bound the \emph{actual} search. For the proof
only, choose a constant $B_0>200$ with $B_0\delta_0>65$ in
Lemma~\ref{lem:prime}. Put
\[
 a_0=\floor{\frac{\log d}{B_0\log N}},\qquad
 x=((1+\eta)r_{\rm target})^{1/a_0}.
\]
Since $\log_2 d=N/2+O(\log N)$, eventually $1\le a_0\le N+2$
and
\[
 0\le\log x-B_0\log N
     \le\frac{B_0\log N+\log(2(1+\eta))}{a_0}=o(1).
\]
Thus $x>N^{20}+4D$ and $k\le x^{\delta_0}$. Raising a prime
given by Lemma~\ref{lem:prime} to power $a_0$ increases $x^{a_0}$
by a factor at most $\exp(a_0x^{-1/10})=1+o(\eta)$. Hence it
satisfies \eqref{eq:primewindow} and occurs before $N^{B_0+1}$,
eventually within both caps.

Even trial division throughout this shorter search is polynomial
in $N$. At the full cap, each trial power has
$O((N+2)(1+\log N)^2)$ bits. There are only finitely many inputs
below the threshold in the proof and all their searches are
bounded. This gives one polynomial bound, without supplying
$\delta_0$, $B_0$ or a table of exceptions to the algorithm.

For \emph{any} actual success, \eqref{eq:primewindow} implies
$d\le r\le3d$ and
\[
 r-kn/r\ge r(1-(1+\eta)^{-2})>k+1
\]
eventually. This gives the capacity test in \eqref{eq:orbittests}.
Also $r\ge(1+\eta)kn/d$ gives the stated lower bound on $H_0$.
Now $H_0\le d$, $k\le N^{64}$ and $p_1\ge N^{20}$, yielding
\eqref{eq:orbitsizes} with the bound on the first success.
\end{proof}

\subsection{The orbit matrix}

Let $\Gamma$ be the subgroup of order $k$ in
$\F_{p_1}^{\,\times}$. Test $\gamma^k=1$ on the prime field to
obtain its elements, using $k\mid p_1-1$. Take the least word in
each orbit of $\Gamma$ on $\F_r^\times$, in increasing order, for the
first cell indices. Equivalently, the first nonzero digit must be
least in its scalar orbit, since multiplication by $\gamma$ acts
coordinatewise and freely on this digit. Give each cell all labels
in $\F_r$ in word order. For two cell indices $z,u$ put a one at
$((z,y),(u,y'))$ exactly when
\begin{equation}\label{eq:orbit}
                    y+y'=\gamma zu\quad(\gamma\in\Gamma).
\end{equation}
The $k$ sums are distinct since $zu\ne0$. Keep the first $n$
vertices of this product order, possible by \eqref{eq:orbittests}.
Let $B_1$ be the resulting matrix.

\begin{lemma}\label{lem:orbit}
The symmetric matrix $B_1$ admits efficient interval counts.
Its row sums belong to $[kM_1,kM_1+k]$ and
\[
                    \norm{B_1-(k/r)\J}\le\sqrt r .
\]
\end{lemma}

\begin{proof}
Before restriction, the constant label frequency gives $k$ on
every cell pair and cancels against $(k/r)\J$. At a nonprincipal
frequency $\chi$ the matrix on the cells has entries
$\sum_{\gamma\in\Gamma}\chi(\gamma zu)$. The full matrix
$(\chi(zu))_{z,u\in\F_r}$ has norm $\sqrt r$ by character
orthogonality. Restrict to nonzero indices and compress on both
sides to the orthonormal vectors $k^{-1/2}\one_{\Gamma z}$.
There are $k$ ways to realize each product of two group elements,
so the compressed entries are exactly the required sums.
Restriction to $n$ positions cannot increase this centered norm.
Each of the $M_1$ complete cells contributes $k$ entries per
row and the last fragment contributes at most $k$.

The representatives form a union of at most $ap_1$ cylinders,
indexed by the position and value of the first nonzero digit.
Their ordered lengths give ranking and inversion. Within each
cylinder the representative rank differs by a constant from the
ordinary field-word rank. For two prefixes, aggregate complete
cells first. In the pair of cut cells count \eqref{eq:orbit}
for each $\gamma$ by the affine sum rule of
Section~\ref{sec:tools}. All operations are efficient by
Lemma~\ref{lem:search}.
\end{proof}

\subsection{Cayley shifts and their projections}\label{sec:cayley}

In $B_1$, division by $r$ gives the cell and label ranks as quotient
and remainder. Whole cells leave a deficit $H_0$, which the last
fragment reduces by at most $k$. In new coordinates we add about
$H_0-R$ entries per row by translations, reserving $R=O(\sqrt{H_0})$
for the final repair. Projecting onto shorter words lets us switch
matchings locally and bound the norm of the change.

Keep the base $q_{\rm C}=65537$ and the fiber size $D=q_{\rm C}^\ell$
chosen before \eqref{eq:primewindow}. Let $L=q_{\rm C}^b$ be the
least power of this base at least $n$, and $P=q_{\rm C}^m$ the least
with $P^2\ge2q_{\rm C}H_0$. Read a vertex number as a word of $b$
digits in this base. Fixing the first $2m$ digits gives a
\emph{second cell}, of size $Q=L/P^2$. Fixing the first $b-\ell$
digits gives a \emph{fiber}, of size $D$.

Use the field $K=\F_P$. Reserve degree $R=200P$ for the repair
and choose $h$ directions, each giving $P-1$ shifts, for a total
of $t$ shifts, where
\[
  h=\floor{\frac{(H_0-R)L}{(P-1)n}},\qquad t=h(P-1).
\]
Require
\begin{equation}\label{eq:caytests}
\begin{gathered}
 H_0>R,\qquad R\ge500,\qquad n\ge30R,\qquad
                  60R<\min(r,Q),\qquad D<r,\\
 2m+\ell\le b\le5m,\qquad 0\le h\le P,\qquad
                2k+2\le R/20,\qquad k+3P+1\le R/20 .
\end{gathered}
\end{equation}
Indeed $n\le L<q_{\rm C}n$ and
$2q_{\rm C}H_0\le P^2<2q_{\rm C}^3H_0$, so by
\eqref{eq:orbitsizes},
\[
       P=\Theta(\sqrt{H_0})=r^{1/2+o(1)},\qquad Q=r^{1+o(1)},
       \qquad b/m\to4,\quad \ell=o(m).
\]
Also $h\le q_{\rm C}H_0/(P-1)\le P$. All tests therefore pass
eventually.

On all $L$ words use the Cayley graph of $\F_{q_{\rm C}}^b$ with
digitwise addition and the $t$ shifts
\begin{equation}\label{eq:shifts}
  \pi_b(\lambda,\lambda\xi,\lambda\xi^2,\lambda\xi^3,\lambda\xi^4),
    \qquad \lambda\in K^\times,\quad
             \xi\text{ among the first }h\text{ words of }K .
\end{equation}
Here $\pi_j$ retains the first $j$ prime-field digits of the five
coordinates. For comparison, before projection and with all
directions this generating set occurs on the line side of the
Wenger graph $W_4(P)$, joining two lines if they have a common
point. See Cioab\u{a}, Lazebnik and Li~\cite[(6)--(7)]{CLL} for
that description and the character calculation. We give the
bounds needed for the selected directions at both projection
lengths.

Both projections $\pi_b$ and $\pi_{b-\ell}$ retain
$\lambda,\lambda\xi$. These distinguish the shifts, which avoid
zero and are closed under negation. Between
two second cells there is at most one matching, a translation
when present. The same holds for fibers. No second cell is joined
to itself.

\begin{lemma}\label{lem:directions}
For $j=b,b-\ell$ let $A_j$ be the matrix obtained with projection
$\pi_j$ in \eqref{eq:shifts}, on all $q_{\rm C}^j$ words. Then
\begin{equation}\label{eq:caybound}
                 \norm{A_j-(t/q_{\rm C}^j)\J}\le5P .
\end{equation}
The restriction $B_2$ of $A_b$ to the first $n$ positions satisfies
\[
 \norm{B_2-((H_0-R)/n)\J}\le6P,\qquad
             \abs{\sum_y(B_2)_{xy}-(H_0-R)}\le3P .
\]
\end{lemma}

\begin{proof}
A nonprincipal character lifts through the surjective projection
to a nonprincipal character of $K^5$. Its value on the displayed
vector is $\chi(\lambda f(\xi))$, for the standard nonprincipal
additive character $\chi$ of $K$ and a nonzero polynomial $f$
of degree at most four. Summation over $\lambda\ne0$ gives $-1$
except at roots of $f$, where it gives $P-1$. With $j_0\le4$
roots among the chosen directions the eigenvalue is $Pj_0-h$.
The principal eigenvalue is $t$. This proves \eqref{eq:caybound}.

For each $\xi$ the neighbors of a vertex visit every block of
specified first field coordinate once, except its own block.
Among the first $n$ positions there are $\floor{nP/L}$ full
blocks and at most one partial block. The contribution for this
direction lies between $\floor{nP/L}-1$ and $\floor{nP/L}+1$,
so differs from $(P-1)n/L$ by at most two. Finally
\[
               0\le H_0-R-nt/L<(P-1)n/L\le P .
\]
This bounds the change of center in norm after restriction and
gives total row error at most $2h+P\le3P$.
\end{proof}

\subsection{Switching at actual collisions}

The sum $B_1+B_2$ can have entries equal to two. We describe
a change of $B_2$ which keeps its counts against complete fibers.
Say that a position is \emph{actual} if its rank is less than $n$.
For each fiber pair with a translation in $A_b$, ask whether
there is an edge of this translation between actual positions
that also occurs in $B_1$. Only in this case replace the
translation on the \emph{whole} pair of fibers by the reflection
\begin{equation}\label{eq:reflection}
                      j+j'\equiv c\pmod D ,
\end{equation}
where $j,j'$ are integer offsets within the two fibers and
the sum is ordinary addition modulo $D$.
Take the least $0\le c<D$ avoiding the sums on \emph{all} edges
of $B_1$ between their actual positions. Then restrict to actual
positions. Call the result $B_2'$.

To see that the choice exists, a fiber meets at most two first
cells since $D<r$. For fixed first cells and $\gamma$, the last
digit in \eqref{eq:orbit} determines $j+j'$ modulo $p_1$. Indeed
the label ranks equal the fiber offsets plus constants on each
such intersection, and their last digits are their residues
modulo $p_1$. Since $2D<p_1$, at most one ordinary sum, hence at
most one residue modulo $D$, is forbidden. This excludes at most
$4k<D$ residues in all. The rule is symmetric. It gives a zero-one
union with $B_1$ and preserves every matching count against a
complete fiber. Only the last, possibly incomplete, opposite
fiber can change an actual row sum, by at most one.

We need to bound the norm of the change even if a vertex has
many collisions. We first control a second moment by comparing
differences in the two coordinate systems. Then we use the
spectrum on the set of fibers to convert the moment into
an operator bound.

\begin{lemma}\label{lem:collisions}
Let $g(w)$ count common neighbors of $w$ in the two lists given
by $B_1$ and $B_2$, before switching. Uniformly in the present
range,
\begin{equation}\label{eq:collision}
                   \sum_{w<n}g(w)^2\le r^{9/4+o(1)} .
\end{equation}
\end{lemma}

\begin{proof}
Orient a common edge from its source to its target. A translation
in \eqref{eq:shifts} specifies their digitwise difference, target
minus source. At each digit there are at most two possible
ordinary digit differences. The translation therefore gives at
most $2^b$ possible ordinary differences of integer ranks. For
each, writing a rank in quotient and remainder modulo $r$ gives
at most two possibilities for the pair of differences of first
cell ranks and first label ranks, since the latter difference
lies in $[1-r,r-1]$.

In the first coordinates write the endpoints as $(z,y)$ and
$(u,y')$. For a specified pair of representative cylinders in
Lemma~\ref{lem:orbit} the first cell rank difference determines
the ordinary field-word rank difference of $z,u$. Conversely
to the digit calculation above, a fixed ordinary difference of
two $a$-digit ranks gives at most $2^a$ possibilities for the
field difference. Starting with the least significant digit,
the ordinary difference specifies that digit difference modulo
$p_1$. Choosing one of its at most two lifts fixes the remaining
difference after subtraction and division by $p_1$. Apply this to
both the indices and the labels. Thus each shift gives at most
\[
          2^{b+1}(ap_1)^2\,2^{2a}\le r^{1/8+o(1)}
\]
possible pairs $(u-z,y'-y)$, since $q_{\rm C}>2^{16}$,
$q_{\rm C}^b=L=r^{2+o(1)}$ and \eqref{eq:orbitsizes} holds. Over
all shifts the number of pairs is at most
$W=t\,2^{b+1}(ap_1)^2\,2^{2a}\le r^{9/8+o(1)}$,
using $t\le q_{\rm C}H_0$.

Fix \emph{one} multiplier $\gamma$. If the field differences to
target $i$ are $(h_i,v_i)$ then \eqref{eq:orbit} gives
\begin{equation}\label{eq:twodiff}
                      2y+v_i=\gamma z(z+h_i).
\end{equation}
A single difference pair allows at most $r$ sources since $z$
determines $y$ in odd characteristic. For two distinct targets
at the same source we have $h_1\ne h_2$, since a target cell and
$\gamma$ specify just one partner. Subtracting the equations gives
\[
          z=\frac{v_1-v_2}{\gamma(h_1-h_2)},\qquad
          y=\frac{\gamma z(z+h_1)-v_1}{2}.
\]
Both targets are then fixed as well. Thus at this multiplier there
are at most $rW+W^2$ ordered pairs of collisions with a common
source, counting identical pairs in the first term. Write
$g=\sum_{\gamma\in\Gamma}g_\gamma$ by multiplier. Cauchy--Schwarz
gives $\sum_w g(w)^2\le k^2(rW+W^2)$, proving
\eqref{eq:collision}.
\end{proof}

\begin{lemma}\label{lem:switch}
We have $\norm{B_2'-B_2}=O(P)$.
\end{lemma}

\begin{proof}
Let $C$ be the entrywise absolute value of $B_2'-B_2$, with row
sums $b_w$. For $w$ in a fiber $F_0$, each switched partner fiber
has a witness counted by some $g(v)$ with $v\in F_0$, and costs
at most two entries at $w$. Thus, summing on actual positions,
\[
 b_w\le2\sum_{v\in F_0}g(v),\qquad
             \sum_w b_w^2\le4D^2\sum_w g(w)^2.
\]
In the second bound we used Cauchy--Schwarz within each fiber.

Take a nonnegative unit Perron vector $v$ of $C$ for
$\Lambda=\norm C$. Extend it by zeros and let $u$ be the unit
vector of its Euclidean lengths on fibers. A block of $C$ is
bounded entrywise by two restricted matchings, and can occur
only at an edge of $A_{b-\ell}$. Consequently
\[
 \begin{aligned}
 \Lambda &\le 2u^\top A_{b-\ell}u
           \le 10P+2(tD/L)\norm{u}_1^2,\\
 \Lambda\norm{u}_1&\le\Lambda\norm v_1
                  =\sum_w b_wv_w\le\Big(\sum_w b_w^2\Big)^{1/2}.
 \end{aligned}
\]
The first line uses \eqref{eq:caybound} on the $L/D$ fibers,
and the second uses $\norm u_1\le\norm v_1$. Since
$tD/L\le r^{-1+o(1)}$ and $D=r^{o(1)}$, if $\Lambda>20P$ we get
$\Lambda^3\le4(tD/L)\sum_w b_w^2\le r^{5/4+o(1)}$
by Lemma~\ref{lem:collisions}. Hence in all cases
$\Lambda\le20P+r^{5/12+o(1)}=O(P)$. This also bounds the norm of
the signed change by entrywise domination.
\end{proof}

\subsection{Interval counts and the bound near integers}

For two prefixes in $B_2$ decompose into cylinders in base $q_{\rm C}$.
Their digitwise differences have constant multiplicity on a
cylinder, so we need only count shifts in a prescribed prefix
of digits. If it ends within $\lambda$, multiply the number of
nonzero completions by $h$. Once $\lambda\ne0$ is fixed, any
constraints on $\lambda\xi$ are affine in $\xi$ with one interval
restriction. Once $\lambda\xi$ is also fixed, division gives $\xi$
and the remaining digits can be tested directly.

For $B_2'$ a correction can be needed only for the two cut fibers.
Completeness here is measured against the original size $D$.
If either side is complete, the old and new counts agree. On
the cut pair recover the possible translation by the first two
field coordinates and check the other fixed digits. Test for
collisions and find the least allowed residue in
\eqref{eq:reflection} using \emph{all actual positions} on this
pair, even those outside the query. Then use the prescribed
matching on the two fragments in the query. This is efficient
since $D<16q_{\rm C}(k+1)$, so even $D^2$ singleton tests cost only
polynomial time. No enumeration of displacements in
Lemma~\ref{lem:collisions} is used.

\begin{proposition}\label{prop:small}
In the range $1/2\le\beta\le N^{64}$, for all sufficiently large
$n$ the tests pass and the graph after repair has efficient
interval counts and satisfies \eqref{eq:small}.
\end{proposition}

\begin{proof}
Use $B=B_1+B_2'$ in Lemma~\ref{lem:repair}. Each interval of
length at most $60R$ meets at most two first cells and at most
two second cells by \eqref{eq:caytests}. Switching stays within
the indicated pairs of second cells and preserves the bound of
one partner per opposite second cell. Thus each vertex has at
most $2k+2$ partners in the interval. Its row sum differs from
$d-R=kM_1+H_0-R$ by at most $k+3P+1$. These are precisely
sufficient bounds for \eqref{eq:repfull}--\eqref{eq:repshort}
with $\rho=0$.

Changing the first center $k\J/r$ to $kM_1\J/n$ costs less
than $k$. The second center in Lemma~\ref{lem:directions} leaves
a further change of $R\J/n$. With the switching cost of
Lemma~\ref{lem:switch} and the repair cost,
\begin{equation}\label{eq:smnorm}
         \lambda_*\le\sqrt r+O(k+P+R)=\sqrt r+O(\sqrt{H_0}).
\end{equation}
Rounding up affects the leading term $\sqrt r$, whereas rounding
down increases the cost of filling the deficit. Indeed
$H_0/d=1-kn/(dr)+O(k/d)$. In the ceiling case
$r/d=(1+O(\eta))k/\beta$ and $H_0/d=O(\eta+k/d)$.
In the floor case $r/d=1+O(\eta)$ and
\[
         H_0/d\le(\beta-k)/\beta+O(\eta+k/d).
\]
Since $\sqrt\eta=N^{-1}$ and both $\sqrt{k/d}$ and $p$ are
$o(N^{-1})$ here, division of \eqref{eq:smnorm} by
$\sqrt{d(1-p)}$ gives \eqref{eq:small}, using
$N^{-1}=O(1/\log n)$. All estimates and tests are uniform in the
range.
\end{proof}

\section{The binary graph and interval queries}\label{sec:binary}

Throughout Sections~\ref{sec:binary} and~\ref{sec:array} suppose $\beta>N^{64}$,
with the test and fallback convention of Section~\ref{sec:rule}.
We start afresh with binary words. There will be $T$ types,
$S^2$ cells per type and $Q$ labels per cell. Between two cells
we put $t$ matchings and allow one extra matching for a fractional
correction. Thus $TS^2Q$ should be just above $n$ and $TS^2t$
close to $d$. The main issue is the norm of the $t$ matchings.
We describe the property needed of their slope lists before
constructing them in Section~\ref{sec:array}.

\subsection{Dimensions and rounding}

A table will have $q$ rows. The bit budget $w$ sets our precision
through $U$, and $V_*$ ensures that the size requirements account
for both this precision and the length of a vertex number. Put
\[
          q=256,\qquad w=\floor{(\log_2\beta)/8192},
                 \qquad U=2^w,\qquad V_*=\max(N,U).
\]
We use $b$ bits for a label and $\ell$ for each cell coordinate.
The reference value $b_0$ is for equal lengths. Take all extrema
for $b_0,b,\ell$ over positive even exponents. With $T_{\rm target}$
the desired number of types before rounding, set
\begin{equation}\label{eq:dimensions}
\begin{aligned}
 b_0&=\max\{b':qU2^{3b'}\le n\},\\
 b&=\max\big(b_0,\min\{b':2^{b'}\ge V_*^{12}/p\}\big),
                              & Q&=2^b,\\
 \ell&=\max\{\ell'\le b:qU2^{2\ell'}Q\le n\},
                              & S&=2^\ell,\\
 T_{\rm target}&=n/(S^2Q),\\
 m&=\min\{m'\in\mathbb Z_{\ge1}:8qm'+2\ge T_{\rm target}\},
                              & T&=8qm+2.
\end{aligned}
\end{equation}
The step $8q$ allows pairs of intervals in Section~\ref{sec:array}.
Let $M$ count the complete cells and reserve degree $R$ for the
repair. We choose the number of whole matchings and the frequency
of the extra matching by
\begin{equation}\label{eq:quota}
 M=\floor{n/Q},\qquad R=V_*^3 S,\qquad
 t=\floor{\frac{d-R}{M}},\qquad
 i_0=\floor{S\left(\frac{d-R}{M}-t\right)} .
\end{equation}
Changing $t$ by one changes the contribution from complete cells
by $M$. Adding a matching $i_0$ times per $S$ cells refines the
step to $M/S$, since the two floors give
\[
           0\le d-R-M(t+i_0/S)<M/S .
\]
The algorithm checks the following conditions.
\begin{equation}\label{eq:binchecks}
\begin{gathered}
 U\ge16,\quad \ell\ge N/5,\quad \ell\le b\le2\ell,\quad T\le V_*^2,\quad
 qU\le T_{\rm target}<64qU,\\
 T_{\rm target}\le T<T_{\rm target}+8q,\quad
 M>0,\quad d>R,\quad R\ge500,\quad n\ge30R,\\
             0\le i_0<S,\quad
 V_*^{12}/2\le t\le\min(pQ,S/2),\qquad
                         t<4V_*^{12}\ \text{if }b>\ell .
\end{gathered}
\end{equation}

\begin{lemma}\label{lem:dimensions}
For all sufficiently large inputs in this range the choices exist
and pass \eqref{eq:binchecks}. Uniformly,
\begin{equation}\label{eq:binfacts}
\begin{gathered}
 m\asymp T\asymp U,\quad m\le8U+1,\quad
          n\le TS^2Q<(1+8/U)n,\quad t=pQ+O(1),\quad d\sim TS^2t,\\
 \frac R{\sqrt d}=O(V_*^{-3}),\quad
 \frac{NTS}{\sqrt d}=O(V_*^{-4}),\qquad
                \sqrt{\frac{Tt}{S}}=O(V_*^{-4})\quad(b>\ell).
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
We have $U\to\infty$, $\beta\ge V_*^{64}$ and
$\log_2 V_*\le\max(\log_2 N,N/8192)$. In particular
$d\ge\sqrt n\,V_*^{32}$. If $b=b_0$, then $\ell=b$ and
$qUS^3\le n<64qUS^3$, so $\ell\ge N/5$ eventually.
If $b>b_0$, we have $Q<4V_*^{12}/p$ and
$n/(qUQ)>d/(4qUV_*^{12})\to\infty$. Thus $\ell$ exists, $\ell<b$,
and $n<16qUS^2Q$. In particular
\[
           S^2>\frac{d}{64qUV_*^{12}},\qquad
           \frac{S^2}Q>\frac{\beta}{256qUV_*^{24}}.
\]
These give $\ell\ge N/5$ and $b\le2\ell$ eventually.
The bounds for $T_{\rm target},m,T$ and $TS^2Q$ now follow by minimality of
$m$, using $T_{\rm target}\ge qU$.

In both cases $R/M=O(V_*^3/S)=o(1)$ and $pQ\ge V_*^{12}$.
If $b=\ell$ then $pQ\le S/2$, and otherwise $pQ<4V_*^{12}=o(S)$.
In particular $R>pQ$ eventually. Since
\[
                 \frac{d-R}{M}=pQ+\frac{pQ\{n/Q\}-R}{M},
\]
we obtain $t=pQ+O(1)$ with $t\le pQ$. This gives the remaining
tests and $d\sim TS^2t$. The first two error estimates follow
from $t\ge V_*^{12}/2$, $T\le V_*^2$ and $N\le V_*$. For the
last use $Tt/S<4V_*^{14}/2^{N/5}$ when $b>\ell$.
\end{proof}

\subsection{The required slope lists}

Take $E=\F_S$ and let $K=\F_{S^2}$ be its quadratic extension.
Write $\Tr$ for the relative trace $K\to E$ and fix $\alpha\in K$
by solving $\Tr(\alpha)=1$. The kernel of $\Tr$ is $E$, so
$K=E\oplus\alpha E$. This decomposition encodes a cell as one
field element. To separate the two operator factors we use a
second decomposition, which is orthogonal for the absolute trace pairing.
\begin{equation}\label{eq:orth}
                      K=\alpha^{-1}E\perp\alpha E .
\end{equation}
Indeed products between the two subspaces lie in $E$, and the
pairing on $\alpha E$ is the trace pairing
$[z,z']=\tr_E(zz')$ since $\Tr(\alpha^2)=1$. The pairing on
$\alpha^{-1}E$ is nonsingular and nonalternating, since
$\Tr(\alpha^{-2})\ne0$ and squaring permutes $E$.

For orthonormal coordinates on $\alpha^{-1}E$, start with the
ordered polynomial basis of $E$ multiplied by $\alpha^{-1}$.
Split off the first norm-one vector in the current ordered basis
whenever possible. At each perpendicular-space step here and
in Section~\ref{sec:planes}, solve the orthogonality equations
in the current ordered basis, using the resulting nullspace
basis in the order of Section~\ref{sec:tools}.
If all remaining basis vectors have norm zero the form there is
alternating. Split it into hyperbolic pairs, taking the first pair
of basis vectors of pairing one and passing to their perpendicular
space at each step. A norm-one vector $e$ perpendicular to a
hyperbolic pair $f,g$ can be replaced together with it by the
orthonormal triple $e+f,e+g,e+f+g$. Use the first available
norm-one vector each time and append the triple in this order.
This gives the required coordinates.

On a binary space with pairing $[\ ,\ ]$ write
\[
          (P_zF)(a)=F(a+z),\qquad
          (Z_wF)(a)=(-1)^{[w,a]}F(a).
\]
We use the trace pairing on $K$ and its restrictions in
\eqref{eq:orth}. On the second factor define
\[
        T_z=P_{\alpha z}Z_{\alpha z}\quad(z\in E),
 \qquad T(\mathcal D)=\sum_{z\in\mathcal D}T_z
                          \quad(\mathcal D\subseteq E).
\]
Here the subscripted operators act on functions on $\alpha E$.
In particular,
\begin{equation}\label{eq:twist}
       T_zT_{z'}=(-1)^{[z,z']}T_{z+z'},\qquad
       T_z^\top T_{z+h}=(-1)^{[z,h]}T_h .
\end{equation}
They are commuting real orthogonal matrices. If $\mathcal D$ is a coset
of a nonsingular subspace, then
\begin{equation}\label{eq:coset}
                         T(\mathcal D)^\top T(\mathcal D)=|\mathcal D|\,\mathrm{Id} .
\end{equation}
Indeed for each nonzero difference in the subspace the signs in
\eqref{eq:twist} sum to zero on the coset. In particular
$\norm{T(E)}=\sqrt S$.

Use types $I=(x_c,h)$ with $x_c\in\mathbb Z/(4qm+1)\mathbb Z$ in
least nonnegative residue order and $h\in\F_2$, in that order.
Thus there are $T$ types. The following lemma is proved in
Section~\ref{sec:array}.

\begin{lemma}\label{lem:lists}
On passing the tests of Sections~\ref{sec:binary}
and~\ref{sec:array}, each ordered pair of
types has a word
$r_{II'}\in\alpha^{-1}E$. For each unordered pair, allowing
equality, there is an ordered list $\mathcal Z_{II'}$ of $t$
distinct elements of $E$ and a reserved $z^*_{II'}$ outside it.
Thus reversing the pair exchanges the two words and keeps both
the list order and the reserve. Put $p_0=t/S$, the proportion
of slopes used. The array with blocks
\begin{equation}\label{eq:nominal}
 \cA_{II'}=P_{r_{II'}}Z_{r_{I'I}}\otimes
                 \big(T(\mathcal Z_{II'})-p_0 T(E)\big)
\end{equation}
satisfies
\begin{equation}\label{eq:arraybound}
          \norm{\cA}\le(1+O(U^{-1}))\sqrt{Tt(1-p_0)} .
\end{equation}
One can efficiently obtain the words and the reserve, count
entries in the list satisfying any given polynomial number of
binary affine equations, and rank and retrieve entries in list
order. The finite dimension and capacity tests in the construction
are efficient and pass for all sufficiently large inputs here.
\end{lemma}

In the norm estimate we count nominal matchings with multiplicity.
The fraction $p_0$ of slopes may differ from the fraction $t/Q$ of
labels covered. For $b=\ell$, we have $p_0=p+O(1/Q)$ and need the
factor $1-p_0$. At each nonprincipal label frequency in this case,
subtracting $p_0$ times the full slope sum in \eqref{eq:nominal}
deletes precisely the nominal entries with repeated matchings.
For $b>\ell$ we first restore the full slope term and then bound
the changes of sign.

In the exceptional case \eqref{eq:exception} we change only the first
parts of the matchings, using ranks in the full list. The truncation
used to prove Lemma~\ref{lem:lists} affects neither these ranks
nor the reserve.

\subsection{From slopes to matchings}

Use the product order on
\[
                      (I,x,v,y),\qquad x,v\in E,
\]
with label $y$ specified below. The successive prefixes $I$,
$(I,x)$ and $(I,x,v)$ specify a type, a \emph{supercell} and a
cell. Write $X=\alpha x+v$ in $K$ and use $(I',u,v',y')$,
$X'=\alpha u+v'$
at the other endpoint. Let $D_{\rm lab}$ be spanned by the first
$b-\ell$ basis vectors of $E$ in its field representation. Labels
are linear functionals over $\F_2$ on the space
\[
              H_{\rm lab}=E\oplus\alpha D_{\rm lab},\qquad
                           \mu=e+\alpha c\in H_{\rm lab} .
\]
There are $Q$ labels. The first part of a label is its restriction
to $E$, identified with $E$ by the trace pairing. Order it in
two coordinate words of length $\ell/2$ in the field basis.
The second part consists of the values on the indicated basis of
$\alpha D_{\rm lab}$, in order. Frequencies on the label group
are indexed by $\mu\in H_{\rm lab}$, with character $y\mapsto(-1)^{y(\mu)}$.

For the type pair write $\mathcal Z=\mathcal Z_{II'}$ and
$z^*=z^*_{II'}$. To each $z\in E$ associate the functional
\begin{equation}\label{eq:func}
 f_z(\mu)=\tr_K\!\left(\mu^2 XX'+\mu\big(
 r_{II'}X+r_{I'I}X'+\alpha z(X+X')\big)\right).
\end{equation}
This is binary linear in $\mu$ since squaring is additive.
The intended matching at $z\in\mathcal Z$ is $y+y'=f_z$.
The first part of $f_z-f_0$ is
\[
             z\Tr(\alpha(X+X'))=z(x+v+u+v').
\]
Thus all $t$ first parts are distinct and avoid the first part
of $f_{z^*}$, except when
\begin{equation}\label{eq:exception}
                    \Tr(\alpha X)=\Tr(\alpha X').
\end{equation}

On \eqref{eq:exception} we change just the first parts. Read the
two coordinate words as a point of $\F_L^2$, $L=\sqrt S$, by the
polynomial basis convention. List the nonzero points by directions
$(a,a\xi)$ in increasing order of $\xi\in\F_L$, then $(0,a)$,
using nonzero $a$ in digit order within each direction.
For~$0\le j<t$ take the slope $z_j$ of rank $j$ in the actual list
$\mathcal Z$. Use the first part of $f_0$ plus the plane point of
rank $j$, and retain the second part of $f_{z_j}$. There are
enough points since $t\le S/2$. The new first parts are distinct
and avoid the reserved first part, which on \eqref{eq:exception}
equals that of $f_0$.
This prescription is unchanged on reversal, including the order
used to make the replacements. Denote the resulting symmetric
zero-one matrix of whole matchings on $TS^2Q$ positions by $B_t$.

We record two properties of the plane list. The sum of any
nonprincipal additive character over a prefix is $O(L)$. Indeed
at most one direction is annihilated, since two distinct directions
span the plane. Each other complete direction contributes $-1$,
and the last fragment costs at most $L$. Also, points in such a
prefix satisfying a given cylinder in coordinate order can be
counted efficiently, even with a fixed translation of the
cylinder. If just some first-coordinate bits are prescribed,
each complete nonvertical direction gives one point per allowed
nonzero first coordinate. Once that coordinate is fixed and
nonzero, constraints on the second are affine in the slope with
a prefix restriction on it. The vertical and partial directions
require just affine tests and a scalar interval. The rank of a
nonzero point follows by division or the vertical rule.

\subsection{The norm of the whole matchings}

\begingroup
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 1pt}

\begin{lemma}\label{lem:whole}
Assuming Lemma~\ref{lem:lists},
\[
               \norm{B_t-(t/Q)\J}
                 \le (1+O(U^{-1}))\sqrt{d(1-p)} .
\]
\end{lemma}

\begin{proof}
The principal label frequency gives exactly the center. Fix a
nonzero $\mu\in H_{\rm lab}$. Work first with the nominal matchings
\eqref{eq:func}, counting repetitions, and subtract $p_0$ times
the analogous sum over all $S$ slopes at each type pair.
Permute the cell words to $Y=\mu X$, $Y'=\mu X'$. The expression
inside the trace becomes
\[
         YY'+(r_{II'}+\alpha z)Y+(r_{I'I}+\alpha z)Y' .
\]
Let $\cW$ be the Walsh matrix on $K$ with entries
$S^{-1}(-1)^{\tr_K(YY')}$. It is an orthogonal involution, with
$\cW Z_w\cW=P_w$. Hence after division by $S$ and left
multiplication by $\cW$ within every type, a single slope gives
\[
       P_{r_{II'}+\alpha z}Z_{r_{I'I}+\alpha z}
             =P_{r_{II'}}Z_{r_{I'I}}\otimes T_z
\]
in \eqref{eq:orth}. This identifies the centered array exactly
with \eqref{eq:nominal}. Its bound, on restoring the scale, is
$(1+O(U^{-1}))S\sqrt{Tt(1-p_0)}$.

We now pass back to the actual matchings. For each type pair,
\eqref{eq:exception} consists of corresponding equal cosets of
$\alpha^{-1}E$. On a pair of matching cosets, when $e\ne0$,
the phase matrix for a single slope has norm $\sqrt S$. Indeed
write the two variables as fixed representatives plus
$\alpha^{-1}a,\alpha^{-1}a'$ with $a,a'\in E$. Up to separate
row and column phases, the matrix is
\[
        \big((-1)^{\tr_E(\Tr(\mu^2/\alpha^2)aa')}\big)_{a,a'\in E}.
\]
The coefficient is nonzero since $e\ne0$ implies
$\mu/\alpha\notin E$, squaring preserves this property, and the
kernel of $\Tr$ is $E$. Character orthogonality gives the claimed
norm. For a changed matching the additional first-part phase on
these cosets is constant for that slope and type pair, so the
bound still holds. The distinct cosets form a direct sum.

If $b=\ell$ then $\mu=e\ne0$. Off \eqref{eq:exception} the first
parts run through all labels over the full set of slopes.
The subtracted sum therefore vanishes there. On
\eqref{eq:exception} all nominal phases agree, so subtracting
$p_0$ times the full sum deletes these entries exactly. Inserting
the actual entries multiplies the $f_0$ matrix on each coset by
the nonprincipal plane sum of size $O(\sqrt S)$. Hence the total
cost over the $T$ by $T$ type array is $O(TS)$.

If $b>\ell$, restore the full-slope term first. This costs at
most $TSp_0\sqrt S=Tt\sqrt S$ by \eqref{eq:coset}. If $e=0$
the first-part changes are invisible. Otherwise the coset bound
just proved gives cost at most $2Tt\sqrt S$ for the changes.
Thus the added errors in the two cases, divided by $\sqrt d$,
are $O(U^{-1})$ by \eqref{eq:binfacts}. Finally
\[
 S^2Tt\le TS^2Qp<(1+8/U)d,\qquad
            p_0=t/S\ge t/Q\ge p-O(1/Q).
\]
Since $1-p\ge1/2$ and $Q\ge S\ge2^{N/5}$, this gives the
stated estimate.
\end{proof}
\endgroup

\subsection{Using the reserve for the fractional degree}\label{sec:quota}

To realize the finer step $M/S$ in \eqref{eq:quota}, we use the
reserved slope to add one matching on selected cell pairs. We choose these
pairs so that every vertex gains exactly $i_0$ neighbors per
complete opposite supercell, while the nonconstant part of this
addition has small norm.

Let $\cI$ consist of the first $i_0$ words of $E$ in ordinary
field order. Put $\zeta=x+u$ and use $\zeta^*=\zeta$ for
$\zeta\ne0$, $\zeta^*=1$ for $\zeta=0$. The change at zero applies
only to the selection of cell pairs.

Add a matching exactly when some activation word $w_{\rm act}$ satisfies
\begin{equation}\label{eq:activate}
                   v+v'=\zeta^* w_{\rm act},\qquad w_{\rm act}\in\cI .
\end{equation}
There is at most one such $w_{\rm act}$. Even on \eqref{eq:exception},
the sum $y+y'$ for this extra matching uses the reserved first
part of $f_{z^*}$ from \eqref{eq:func} and the second part
\[
                     \alpha c\longmapsto\tr_E(c\zeta^4 w_{\rm act}).
\]
This is symmetric and the reserved first part ensures disjointness
from $B_t$. For fixed $I',u$ each $w_{\rm act}$ gives a different $v'$.
Denote the additional matrix by $B_+$.

\begin{lemma}\label{lem:extra}
We have
\[
             \norm{B_+-(i_0/(SQ))\J}\le (4\ell+6)TS.
\]
\end{lemma}

\begin{proof}
Fix the two types and a label frequency $\mu=e+\alpha c$.
The linear terms in the first part of $f_{z^*}$ give separate
row and column phases, since $r_{II'},r_{I'I}$ and $z^*$ are
fixed for the type pair. Remove these phases. Write $a=e^2$.
Since $\Tr(XX')=xu+xv'+vu$, the remaining exponent under
$\tr_E$ is
\[
                    a(xu+xv'+vu)+c\zeta^4 w_{\rm act} .
\]
Take input frequency $\tau+au$ in $v'$ at $u$.
Inserting $v'=v+\zeta^*w_{\rm act}$ gives output frequency $\tau+ax$ in
$v$ at $x$, leaving, for each fixed $\tau\in E$, a matrix with
entries
\begin{equation}\label{eq:polymatrix}
 (-1)^{\tr_E(axu)}
   \sum_{w_{\rm act}\in\cI}(-1)^{\tr_E\left(w_{\rm act}((\tau+a\zeta)\zeta^*
                                              +c\zeta^4)\right)} .
\end{equation}
These frequency shifts are permutations in the two orthonormal
Fourier bases.

When $\tau=a=c=0$ the removed phases are also trivial and the
matrix is $i_0\J$ on the upper words, precisely the contribution
of the stated center. For any other triple, replacing $\zeta^*$
by $\zeta$ costs at most $2S$ in norm, being a diagonal change.
The nonconstant polynomial
\[
                  \tau\zeta+a\zeta^2+c\zeta^4
\]
takes each value at most four times. A cylinder of $s_0$ elements
in $\cI$ is an affine subspace. Its Fourier sum has modulus $s_0$
on $S/s_0$ frequencies, the perpendicular subspace to its direction,
and vanishes elsewhere. In a fixed row or column $\zeta$ runs
through $E$, so the sum of absolute values from this cylinder is
at most $4S$. There are at most $\ell+1$ cylinders by splitting
the binary prefix at its one bits. This gives $(4\ell+6)S$ for
one pair of types, and hence the claimed bound by the block norm
inequality.
\end{proof}

\subsection{Restriction and degree repair}

Keep the first $n$ positions of $B_t+B_+$, obtaining a matrix
$B$. The last tests before applying Lemma~\ref{lem:repair} are
\begin{align}
       t+S+M/S&\le R/20,\label{eq:testone}\\
       (60R/Q+2)(|t-pQ|+1)+2(t+1+pQ)&\le R/20.\label{eq:testtwo}
\end{align}
Both hold for all sufficiently large inputs. Indeed $M/S\le TS$,
$R=V_*^3 S$, $T\le V_*^2$, $|t-pQ|=O(1)$ and $pQ\le S$
eventually by Lemma~\ref{lem:dimensions} and its proof.

There are $M$ whole cells and $\floor{M/S}$ whole supercells.
The first part of a row sum is $Mt$ plus a number in $[0,t]$.
The additional part is $\floor{M/S}i_0$ plus a number in $[0,i_0]$,
hence differs from $Mi_0/S$ by at most $S$. The rounding error
after \eqref{eq:quota} is less than $M/S$. Combining these three
bounds proves \eqref{eq:repfull} by \eqref{eq:testone}. In any
interval of length at most $60R$, every complete cell contributes
$t$ or $t+1$, and at most two partial cells occur. This gives
\eqref{eq:repshort} with $\rho=p$ by \eqref{eq:testtwo}.

After restriction the cost of changing the combined center
$(t+i_0/S)\J/Q$ to $p\J$ is at most $R+M/S+t+1$, since
$n/Q-M<1$. Lemmas~\ref{lem:whole}, \ref{lem:extra} and
\ref{lem:repair} therefore give the bound
\begin{equation}\label{eq:binfinal}
 \begin{aligned}
 \lambda_*
   &\le (1+O(U^{-1}))\sqrt{d(1-p)}+
       (4\ell+6)TS+R+M/S+t+1+60R+2\\
   &\le (1+O(U^{-1}))\sqrt{d(1-p)}
 \end{aligned}
\end{equation}
by \eqref{eq:binfacts}, since $\ell=O(N)$ and $\sqrt{d(1-p)}\ge\sqrt{d/2}$.

\subsection{Interval counts from a single type pair}

A pair of prefixes of $B$ requires the list for at most one pair
of types. Use the ranks in the full product order even at the last
incomplete block.

\begin{enumerate}
\item Each vertex has $St+i_0$ partners per complete opposite
supercell. First count all complete supercells of the first prefix
against the entire second prefix. Then count the first residual
part against the complete supercells of the second. What remains,
if anything, lies in two cut supercells, where $I,I',x,u$ are fixed.
\item Inside those supercells count complete cell pairs with
weight $Q$ per matching. If exactly one cell is cut, use its
fragment size in place of $Q$. For these cases the number of
matchings is $t$ plus the indicator of \eqref{eq:activate}.
The sum of the indicators uses affine equations on $v,v',w_{\rm act}$
with the two cell ranges and the prefix $\cI$. The solution $w_{\rm act}$
is unique whenever present.
\item In two cut cells the values $v,v'$ are fixed. Split the
label prefixes into cylinders and form their sum cylinders with
the multiplicities in Section~\ref{sec:tools}. Away from
\eqref{eq:exception}, testing \eqref{eq:func} against a prescribed
sum cylinder imposes binary affine conditions on $z$. Count the
entries satisfying them by Lemma~\ref{lem:lists}.
\item In the exceptional case, if the sum cylinder specifies at
most the first part, subtract the first part of $f_0$ and use the
plane prefix count following \eqref{eq:exception}. If it also fixes
second-part digits, the entire plane point is specified. Reject
zero and ranks outside $[0,t)$. Retrieve the slope at its rank
in the actual list, then test the retained second-part digits
of \eqref{eq:func}.
\item In either case count the possible extra matching separately,
using \eqref{eq:activate} and its actual label sum.
\end{enumerate}
This gives efficient counts for $B$ and therefore for the repaired
matrix. Neither grouping step depends on the number of intervening
types. It remains to prove Lemma~\ref{lem:lists}.

\section{Constructing the slope lists}\label{sec:array}

The key to bounding \eqref{eq:nominal} is a weighted sum of squares.
After setting aside a short tail and removing a common orthogonal
factor, the weights $T(\mathcal Z)-p_0T(E)$ will be commuting real
symmetric matrices.

Reversing a pair of types must exchange the words and preserve
the weight. There may also be far more types than orthogonal
directions available for the words.

We group positive cyclic differences into intervals. Only the
intervals need separate directions. Inside a pair of intervals
we use complementary sequences. The use of signed groups and
sequences with cancelling autocorrelations to construct Hadamard
matrices has a substantial history, including work of
Craigen~\cite{Craigen} and Du and Jiang~\cite[Section IV]{DuJ}.
We give the matrix calculation with the required order of the
two words and with variable commuting weights.

\subsection{Lengths of the cyclic intervals}

Let
\[
        j_*=\floor{\log_2(m+1)},\qquad J=2^{j_*}.
\]
Take one copy of $2^j$ for each $0\le j<j_*$. These powers sum
to $J-1$. Add a second copy of each power occurring in the binary
expansion of $m-(J-1)$. Write the resulting list in nonincreasing
order as $L_1,\ldots,L_{a_L}$, calling the first copy of each power
its basic copy. For instance, $m=13$ gives $4,4,2,2,1$. We have
\begin{equation}\label{eq:lengths}
 \sum_i L_i=m,\quad J-1\le m\le2(J-1),\quad
 a_L\le2j_*,\quad L_{a_L}=1,\quad
 \frac{L_{i-1}}{L_i}\in\{1,2\}\ (i>1).
\end{equation}
We will need subcollections of any integer total length from
zero to $m$. Take greedily in list order whenever the current
length fits the outstanding amount. If length $L$ is skipped,
the smaller powers still have total at least $L-1$. If it is
taken, the remainder still fits in the total left. This proves
the rule.

The cyclic coordinate of a type has order $4qm+1$. Partition the
positive differences $1,\ldots,2qm$ consecutively. For each
$(i,\sigma)$ in order, $1\le i\le a_L$, $0\le\sigma<q$, take two
successive intervals of length $L_i$ with indices $\epsilon=0,1$.
Here $i$ specifies a position in the list, so two equal lengths
still give separate pairs. Number the intervals $j=1,\ldots,r$.
We need just $r=2qa_L\le4qj_*$ directions, one per interval.
Negative differences use their positive opposites, including
the offset measured in the positive interval. The symbol $\sigma$
will specify a translation of an entire table of slopes.

\subsection{Ordered words and a weighted square identity}

Require
\begin{equation}\label{eq:wordcheck}
                        r+3+j_*+1\le\ell .
\end{equation}
By \eqref{eq:binfacts}, $m\le8U+1$ and $j_*\le w+4$. Thus the
left side is at most $(4q+1)(w+4)+4<N/5$ eventually, since
$w\le N/8192$ and $1025/8192<1/5$. In the orthonormal basis of
$\alpha^{-1}E$ use the first directions in order, denoted by
\[
                 e_1,\ldots,e_r,c,f,g,g_1,\ldots,g_{j_*+1}.
\]
Use the $e_j$ for the intervals, $c$ for the type bit, $f$ for
parity, $g$ for zero difference and the $g_\nu$ for the path
encoding the offset. Put
\[
         \mathbf p_j=\sum_{\nu<j} e_\nu+((j-1)\bmod 2)f,\qquad
         v_\nu=g_\nu+g_{\nu+1}\quad(1\le\nu\le j_*).
\]
For $I=(x_c,h)$ and $I'=(y_c,k)$ put $\tau=h+k$ in $\F_2$.
In this subsection write $b_i=\log_2 L_i$ for the offset length.
If $y_c-x_c$ is positive in interval $j$ of length $L_i$, write its
zero-based offset as $\sum_{\nu=1}^{b_i} z_\nu 2^{\nu-1}$. Set
\begin{equation}\label{eq:words}
 \begin{aligned}
 u&=\sum_{\nu=1}^{b_i} z_\nu v_\nu+\epsilon v_{b_i+1},\\
 r_{II'}&=\mathbf p_j+\tau e_j+\tau c+u,\\
 r_{I'I}&=\mathbf p_j+(1+\tau)e_j+\tau c+u .
 \end{aligned}
\end{equation}
This uses at most $g_{j_*+1}$. The formula specifies both
orientations at once. At zero cyclic difference use $g+\tau c$
at both ends, also when the bits differ.

\begin{lemma}\label{lem:square}
Let $C_0$ and the $C_{i,\sigma}$ be commuting real symmetric
matrices of the same size. In a block array $\cL$ use
$P_{r_{II'}}Z_{r_{I'I}}\otimes C_{i,\sigma}$ when the positive
representative up to sign belongs to either interval for
$(i,\sigma)$, and use the same rule with $C_0$ at zero difference.
Then
\begin{equation}\label{eq:square}
    \cL\cL^\top=\mathrm{Id}\otimes\left(2 C_0^2+
                         8\sum_i L_i\sum_{\sigma=0}^{q-1}
                                      C_{i,\sigma}^2\right).
\end{equation}
\end{lemma}

The coefficients on the weight factor in \eqref{eq:square} sum to
$2+8qm=T$. For nonzero differences, averaging over translations
$\sigma$ first gives a sum of row squares by \eqref{eq:rows}.
We then average over tables with weights $L_i/m$. Subtracting a
common center in every row introduces a cross term that varies
with the eigenline. We redistribute points among rows without
changing column totals. This preserves the cross term and lets us
cancel its variation by changing the sum of squares.

\begin{proof}
We first separate the signs coming from the offset $u$. On the
$g_\nu$ coordinates the factor is $P_u Z_u$. These are commuting
symmetric involutions, since each $u$ has even weight and
$P_zZ_zP_{z'}Z_{z'}=(-1)^{z\cdot z'}P_{z+z'}Z_{z+z'}$.
Take a common eigenline. On it $P_uZ_u$ has sign
\begin{equation}\label{eq:path}
        (-1)^{\sum_{\nu<b_i} z_\nu z_{\nu+1}
                          +\ell_1(z)+\epsilon(z_{b_i}+c_1)}
                       \quad (b_i\ge1)
\end{equation}
for a binary linear form $\ell_1$ and bit $c_1$. Indeed
$v_\nu\cdot v_{\nu'}=\one_{|\nu-\nu'|=1}$, so multiplying the
single-coordinate factors produces exactly the adjacent products,
with the remaining signs given by their eigenvalues. For $b_i=0$
there is just a constant sign in each singleton interval.

At a cyclic frequency $e^{\mathrm i\theta}$ let $\xi_j$ be the
sum over positive differences $d'$ in interval $j$ of these signs
times $e^{\mathrm i d'\theta}$. For the two intervals $j,j+1$ of
a pair,
\begin{equation}\label{eq:golay}
                         |\xi_j|^2+|\xi_{j+1}|^2=2L_i .
\end{equation}
This is the binary quadratic path construction of a Golay pair,
as in Davis and Jedwab~\cite[Corollary 5]{DJ} and
Fiedler and Jedwab~\cite{FJ}. For completeness,
when $b_i=0$ both sums have modulus one. For $b_i\ge1$ discard the
unit phases from the interval starts and the constant sign in
the second sequence. The two sums now differ by the
factor $(-1)^{z_{b_i}}$ on each term. Split by the highest bit $z_{b_i}$.
For $b_i\ge2$, the part with $z_{b_i}=0$ uses the shorter path.
Setting $z_{b_i}=1$ introduces the last sign $(-1)^{z_{b_i-1}}$
on that path and a fixed unit phase $\eta$ from the linear and
Fourier terms. Thus the two sums are obtained from a shorter
pair $A,B$ by $(A,B)\mapsto(A+\eta B,A-\eta B)$. For $b_i=1$ the
two shorter sums are $1,1$, giving $1+\eta,1-\eta$ directly.
The sum of squared moduli doubles at each step.
This proves \eqref{eq:golay}, including the singleton case.

It remains to show that different intervals contribute without
cross terms. On the other word coordinates write
\[
          G_j=P_{\mathbf p_j}Z_{\mathbf p_j+e_j},\qquad
          \widetilde G_j=P_{\mathbf p_j+e_j}Z_{\mathbf p_j}.
\]
All $2r$ matrices are symmetric involutions and anticommute in
distinct pairs. In fact the square of $P_zZ_w$ is
$(-1)^{z\cdot w}\mathrm{Id}$ and its commutation sign with $P_{z'}Z_{w'}$
is $(-1)^{z\cdot w'+z'\cdot w}$. Each $\mathbf p_j$ has even weight
and misses $e_j$. At different indices the commutation exponent
is $e_i\cdot \mathbf p_j+e_j\cdot \mathbf p_i=1$ in either order within each
pair. At the same index in opposite orders it is
$e_j\cdot e_j=1$.

Represent the type-bit flip by the first factor in
$J_0=\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)
\otimes P_cZ_c$, with identities suppressed on other coordinates.
This commutes with the involutions, is skew orthogonal and squares
to $-\mathrm{Id}$.
By \eqref{eq:words} the positive and negative coefficients
apart from the offset signs and the weights are respectively
\[
              G_j+J_0\widetilde G_j,\qquad
              \widetilde G_j+J_0G_j .
\]
Indeed equal bits give the first term and unequal bits the
second. The zero coefficient is $(\mathrm{Id}+J_0)P_g Z_g$. Multiply on
the left by the orthogonal matrix $(\mathrm{Id}-J_0)/\sqrt2$. The first
two coefficients become $G_j^++J_0G_j^-$ and $G_j^+-J_0G_j^-$ with
\[
          G_j^+=(G_j+\widetilde G_j)/\sqrt2,\qquad
          G_j^-=(\widetilde G_j-G_j)/\sqrt2 .
\]
The two orientations have sums $\xi_j,\overline{\xi_j}$ because
they use the same offsets. At our frequency the transformed matrix
therefore equals
\[
 \sqrt2 P_g Z_g\otimes C_0+
  2\sum_{j=1}^r
       \big((\Re\xi_j)G_j^++(\Im\xi_j)\mathrm iJ_0G_j^-\big)
                                       \otimes C(j),
\]
where $C(j)=C_{i,\sigma}$ for the indicated interval.

The $G_j^+,G_j^-$ are again pairwise anticommuting symmetric
involutions, by expansion using $G_j^2=\widetilde G_j^2=\mathrm{Id}$.
Multiplying the $G_j^-$ by the commuting Hermitian involution
$\mathrm iJ_0$ preserves the anticommutations and the squares.
Thus the sum over $j$ is Hermitian and its square contributes
$4|\xi_j|^2 C(j)^2$ per interval on the weight factor. The
zero term is skew Hermitian and \emph{commutes} with this sum,
so their cross terms cancel in the product with the adjoint.
It contributes $2 C_0^2$. Using \eqref{eq:golay} gives exactly
\eqref{eq:square}, independently of the eigenline and frequency.
Undoing the transformations leaves the identity factors unchanged.
\end{proof}

\subsection{Rounding with two prefixes}\label{sec:chain}

First we use the lengths in \eqref{eq:lengths} to round the number
of layers of points in a table. The counts must have a prescribed
mean at each index $i$ and an almost constant weighted sum at each
position. Later we will use the same lengths to distribute whole
layers among rows. All cuts and partitions will be fixed
independently of the eigenline.

Let $D_0$ be a power of two and $a=f+\theta$ with $f$ an integer
and $0\le\theta<1$ a multiple of $1/D_0$. In units of the current
length $L_i$, the cumulative length is the integer
$K_i=(L_1+\cdots+L_i)/L_i$. Thus
\[
 K_0=0,\qquad K_i=\delta_i K_{i-1}+1,\qquad
 \delta_1=1,\quad\delta_i=L_{i-1}/L_i\quad(i>1).
\]
For integers $0\le x<D_0$ define
\begin{equation}\label{eq:carry}
 \Delta_k(x)=\one_{x<D_0\{k\theta\}}-\{k\theta\},\qquad
 F_i(x)=a+\Delta_{K_i}(x)-\delta_i\Delta_{K_{i-1}}(x).
\end{equation}
Only two initial intervals of $x$ are tested at index $i$.

\begin{lemma}\label{lem:carry}
For every $i$ and $x$ we have
\[
 F_i(x)\in\{f-1,f,f+1,f+2\},\qquad
 \frac1{D_0}\sum_xF_i(x)=a,\qquad
            \sum_i L_i F_i(x)=ma+\Delta_m(x).
\]
\end{lemma}

\begin{proof}
Write $u=\{K_{i-1}\theta\}$, let $b=\floor{\delta_i u+\theta}$
be the carry
and put $v=\delta_i u+\theta-b$. Then
\[
             F_i(x)-f=b+\one_{x<D_0v}-\delta_i\one_{x<D_0u}.
\]
For $\delta_i=1$ the claim follows from $b=0,1$. For
$\delta_i=2$, if $b=0$ then $v\ge u$, and if $b=2$ then
$v\le u$, excluding the two possible extreme values $-2,3$.
The case $b=1$ is immediate. Each $\Delta_k$ has mean zero since
$D_0\{k\theta\}$ is integral. The weighted sum telescopes by
$L_i\delta_i=L_{i-1}$ for $i>1$, $\Delta_0=0$ and $L_{a_L}=1$.
\end{proof}

\subsection{Planes and the terminal factor}\label{sec:planes}

Return to $T_z$ on the slope space in \eqref{eq:twist}. We use
an ordered orthogonal decomposition of $E$ into nonsingular
binary planes, alternating except for the last. To obtain it,
observe that $[z,z]=\tr_E(z)$ and the trace-zero hyperplane is
$1^\perp$. Its radical is the line spanned by $1$ because $\ell$
is even. Compute a basis of this hyperplane in the polynomial coordinates
of $E$. Extend $1$ to a basis of the hyperplane in the order
of that computed basis and take the span of the added vectors.
It is nonsingular alternating. Split it into hyperbolic pairs
as in the basis construction following \eqref{eq:orth}. Take the
orthogonal complement
of their span in all of $E$ as the last plane, solving in the
original polynomial basis of $E$. Call this
the terminal plane $B_{\rm end}$. In the resulting plane order
each plane is one digit with four possibilities (ordered by its
two bits), the first plane most significant. A suffix is a subspace
supported on a final string of planes. Write $D_{\rm suf}$ for its size.

A prefix of such a suffix, or any translate of the prefix, has
$T$-sum of norm at most $3\sqrt{D_{\rm suf}}$. For a proper prefix
there are at most three complete cosets of size $D_{\rm suf}/4^j$
at each positive depth $j$. Apply \eqref{eq:coset} and sum
$3\sqrt{D_{\rm suf}}\sum_{j\ge1}2^{-j}$. A full suffix satisfies
the bound directly.

On orthogonal factors the $T$-operators multiply without a sign.
On any alternating part each $T_z$ is symmetric by
\eqref{eq:twist}. When every set in a linear combination of
$T$-sums is a union of whole terminal planes, we can extract
the common orthogonal factor
\[
                         O_{\rm end}=T(B_{\rm end})/2
\]
by \eqref{eq:coset}, retaining the factor $2$ in the remaining
weight. More explicitly, on a direct product with the terminal
plane the sum is the sum for the other coordinates tensored
with $2O_{\rm end}$. After removal of $O_{\rm end}$ the remaining matrices are
commuting real symmetric matrices, so we can compute their
squares on common eigenlines.

Let $H$ be the orthogonal sum of $h$ hyperbolic planes. Use
coordinates $(x,y)$ with $h$ bits each, the first and second
bits of the successive pairs. Let $D=2^h$ and $u=D^2$. On a
common eigenline the sign of $T_{(x,y)}$
is
\begin{equation}\label{eq:strip}
                 (-1)^{x\cdot y+\nu\cdot x+\lambda\cdot y}
\end{equation}
for some binary words $\nu,\lambda$. Indeed on either axis the
operators multiply as an ordinary representation, and combining
the axes introduces $(-1)^{x\cdot y}$. A \emph{strip} consists
of one $x$ and all $y$. Its sum is
$D(-1)^{\nu\cdot x}\one_{\lambda=x}$. Thus on each eigenline
just the strip $x=\lambda$ contributes, independently of $\nu$.
The scalar sum over $H$ on this line is
\[
                    \omega_H=D(-1)^{\nu\cdot\lambda}.
\]
All operations below are on sets of points and work simultaneously
on all lines.

\subsection{Splitting rows along a chain of subspaces}

Assume $h\ge1$. Start with the complete set of $u$ points in
one row and two empty rows. Partition the set into at most three
rows. Compare the sums of squared row amplitudes, dividing by $u$
so that an unsplit copy contributes one. If we subtract a common
center in all three rows, including the empty ones, splitting
leaves the cross term unchanged because it preserves the total
amplitude. We will use \eqref{eq:adjust} to tune the sum of squares
and cancel the variation of the cross term in \eqref{eq:cross}.
Other complete orthogonal factors multiply the squares by their
sizes, which we divide out. Coordinates fixed to zero contribute one.

Here are three partitions. The first two give opposite changes
up to one term, and the third will correct just that term.
\begin{enumerate}
\item Separate the nonzero points of $x=0$ from everything else.
Their sum is $P_{\rm axis}=D\one_{\lambda=0}-1$. The change is
\begin{equation}\label{eq:splitaxis}
       \frac{(\omega_H-P_{\rm axis})^2+P_{\rm axis}^2-u}{u}
                         =\frac{2(\omega_H-1)-4P_{\rm axis}}{u}.
\end{equation}
For $\lambda=0$ use $\omega_H=D$, $P_{\rm axis}=D-1$. Otherwise $P_{\rm axis}=-1$.
\item Separating the origin alone gives change $-2(\omega_H-1)/u$
since its sign is one.
\item Fix $1\le j\le h$. Take as sources the strips whose first
one in $x$ is in position $j$. Put their points into two rows
according to $y_j=0,1$, and all nonsources together in the third
row. For each source the two parts of the strip have sums, divided
by $D$, equal to
\[
        \tfrac12(-1)^{\nu\cdot x}
                   \big(\one_{\lambda=x}\ \pm\one_{\lambda=x+\mathbf e_j}\big),
\]
where $\mathbf e_j$ now denotes the $j$th coordinate vector. This follows
by inserting $(1\pm(-1)^{y_j})/2$ in \eqref{eq:strip}.
The pairs $x,x+\mathbf e_j$ of a source and its partner are disjoint for
this fixed $j$. At a source frequency the normalized square
decreases by $1/2$. At its partner the old contribution of one
in the nonsource row remains and the two additional squares
give an increase of $1/2$. All other frequencies are unchanged.
Denote the bits of $\lambda$ by $\lambda[1],\ldots,\lambda[h]$.
Thus, writing $I_j=\one_{\lambda[1]=\cdots=\lambda[j]=0}$ with
$I_0=1$, the change is
\[
                         W_j=I_j-I_{j-1}/2 .
\]
\end{enumerate}
The nested sequence of initial zero strings gives a single
telescoping identity
\begin{equation}\label{eq:chain}
      \sum_{j=1}^h a_j W_j=\frac{4P_{\rm axis}}{u},\qquad
                 a_j=\frac{4\cdot 2^j}{u}.
\end{equation}
Indeed successive coefficients double and $2^h I_h-1=P_{\rm axis}$.
Thus the chain of subspaces on which successive initial bits
vanish supplies exactly the correction needed in
\eqref{eq:splitaxis}. The largest coefficient is $4/D$.

We now use the interval lengths to weight the partitions.
The table at index $i$ enters the average with weight
$L_i/m$. Call one copy of the complete set available at every
index a \emph{layer}. A partition at some indices means splitting
the copy there and keeping it in one row at the others. Use fresh
rows for different layers. We specify the same operation at all
points of any complete factors outside the $h$ planes.

\begin{lemma}\label{lem:adjust}
For any bounded $\gamma\ge0$ the layers can be partitioned so
that the weighted change in normalized squares is
\begin{equation}\label{eq:adjust}
                \frac{2\gamma(\omega_H-1)}u+O(1/m)
\end{equation}
uniformly on the eigenlines. Let $\rho_{\rm unit}=1$ if $h=1,2$
and $\rho_{\rm unit}=(J-1)/m$ if $h\ge3$. For each of
$b_1=\ceil{\gamma/\rho_{\rm unit}}$ repetitions we need at most
three layers if $h=1,2$ and two if $h\ge3$. One additional layer
suffices for the final correction. Each layer uses at most three rows.
\end{lemma}

\begin{proof}
We first obtain one unit, with coefficient $\rho_{\rm unit}$ in place of
$\gamma$ in \eqref{eq:adjust}.

For $h=1,2$ do \eqref{eq:splitaxis} at all indices in the first
layer. For $h=1$ we have $a_1=2$. Use $W_1$ at all indices
in each of the next two layers. For $h=2$ the two coefficients
are $1/2,1$. Use $W_2$ everywhere on the second layer and $W_1$
on a greedy subcollection of total length $\floor{m/2}$ on the
third. By \eqref{eq:chain}, these changes cancel $-4P_{\rm axis}/u$ up to
$O(1/m)$.

For $h\ge3$ use \eqref{eq:splitaxis} only at basic copies on the
first layer. Their weight is $\rho_{\rm unit}=(J-1)/m\ge1/2$. On the second
layer, for each $j$ with $Ja_j\ge1$, do the partition giving
$W_j$ at the basic copy of length $Ja_j$. These lengths are
distinct powers of two and at most $4J/D\le J/2$, so they fit in
a single layer. The omitted lengths $Ja_j<1$ have sum below
two by geometric summation. Since $|W_j|\le1/2$, the weighted
effect of the second layer is
\[
         \frac Jm\sum_j a_j W_j+O(1/m)
                    =\rho_{\rm unit}\,\frac{4P_{\rm axis}}u+O(1/m).
\]
This bounds the entire rounding loss independently of $h$.
In the example $m=13$ above, take $h=3$. The desired
lengths $Ja_j$ are $1,2,4$, so the basic copies alone carry all
three operations on the second layer.

In all cases repeat this unit $b_1$ times.
On a final layer separate the origin alone on a greedy
subcollection of total length
$\floor{m(b_1\rho_{\rm unit}-\gamma)}$. Such a subcollection exists since
$0\le b_1\rho_{\rm unit}-\gamma<\rho_{\rm unit}\le1$. The change has the required
negative sign and the rounding error is $O(1/m)$ since
$|\omega_H-1|/u$ is bounded. As $b_1$ is bounded this proves the lemma.
\end{proof}

\subsection{Slope tables and their centers}\label{sec:tables}

We now prove Lemma~\ref{lem:lists}. Each nonzero difference will
use a translate of one table. The symbol $\sigma$ selects the
translation. After averaging over $\sigma$, the square of the
weight becomes a sum of squares over the rows of that table.
We combine the rounding in Section~\ref{sec:chain} with the
partitions in Lemma~\ref{lem:adjust} to make the cross terms
with the center give the desired variance.

Let $E_0$ be the largest suffix of whole planes in $E$ with
size $S_0$ satisfying $qt4^w/S_0\ge12$. The proportion of selected
points is $p'=t/S_0$ in this working space and $p_0=t/S$ in all
of $E$. Set
\[
 h=\min\{h'\in\mathbb Z_{\ge0}:qp'4^{h'}\ge12\},\quad
                         u=4^h,\qquad A=qp'u .
\]
Require $S_0\ge2t$. If $S_0=S$ this holds by
\eqref{eq:binchecks}. If $S_0<S$, maximality gives
$12\le qp'4^w<48$ and again $S_0\ge2t$.
Thus $h\le w$, and $12\le A<48$ if $h>0$, while
$12\le A\le q/2$ if $h=0$.

Take $D_0=U^2$ as the denominator in \eqref{eq:carry}. Decompose
$E_0$ in order into five orthogonal pieces as follows.
\begin{equation}\label{eq:spaces}
 \begin{array}{c|ccccc}
       & V & H_1 & H_2 & X\oplus Y & B\\ \hline
 \text{size} &q&u&u&D_0^2&b_*\\
 \text{role} &\text{row}&\text{first layers}&\text{second layers}
               &\text{rounding}&\text{terminal block}
 \end{array}
\end{equation}
The last two pieces together have size $L_{\rm base}=D_0^2 b_*$.
Allowing one of $H_1,H_2$ to vary freely as well gives a complete
layer of $uL_{\rm base}$ points. Thus $S_0=qu^2 L_{\rm base}$
and $A=t/(uL_{\rm base})$ is the target number of layers.

Use $h$ hyperbolic planes each for $H_1,H_2$, allowing zero
planes. The axes $X,Y$ have size $D_0$ each and consist of the
two words on $\log_2 D_0$ hyperbolic planes as in
Section~\ref{sec:planes}. Order the bits on each axis by plane
position. Require $b_*$ to be a power of four at least four,
so $B$ includes the terminal plane. This is possible eventually,
since $qu^2D_0^2\le qU^8$ and
$S_0\ge2t\ge V_*^{12}$, all the displayed space sizes being
powers of four. Preceding coordinates outside $E_0$ are fixed
to zero in these tables.

Use $V$ as the $q$ rows in plane order. The rest of $E_0$ forms
the column space $C=H_1\perp H_2\perp(X\oplus Y)\perp B$.
For each $i$ select $t$ positions in $V\oplus C$. Use the list
in row order and within each row the induced plane order, then
translate all positions by the vector of rank $\sigma$ in $V$,
keeping their original order. This specifies the same list for
both intervals of $(i,\sigma)$ and for the opposite differences.
The reserve will be translated with it.

To average over the translations, we temporarily use the center
$p'T(E_0)$ in place of $p_0T(E)$.
For any table $\mathcal D$, let $D_v$ be its set of selected columns
in row $v\in V$, with each column embedded at row zero. Let $z\in V$
be the translation vector of rank $\sigma$. Put
\[
      R_v=T(D_v)-p'T(C),\qquad
      M_z=T(\mathcal D+z)-p'T(E_0) .
\]
The average over translations gives a \emph{sum} over rows,
including the center contribution of every empty row.
\begin{equation}\label{eq:rows}
                \frac1q\sum_{z\in V} M_z^\top M_z
                             =\sum_{v\in V}R_v^\top R_v .
\end{equation}
Indeed translation preserves $E_0$ as a set, so
\[
 M_z=\sum_{v\in V}T_{v+z}R_v
     =T_z\sum_{v\in V}(-1)^{[z,v]}T_vR_v .
\]
The common orthogonal factor $T_z$ disappears in the product.
Averaging the signs kills terms from distinct rows by
nonsingularity on $V$. Equal rows give $R_v^\top R_v$ by
orthogonality of $T_v$.

\subsection{Filling the rows and correcting the squares}

We split the target $t=(a+g)uL_{\rm base}+v$ between two sets of
layers and a final row. The second set has $g$ complete layers.
The first will have $a$ layers on average, with the integer part
$f$ controlling capacity. The final row receives the remainder $v$.
Choose
\begin{equation}\label{eq:layers}
 g=\floor{A/2},\qquad
 a=\frac{\floor{D_0(A-g)}}{D_0},\quad f=\floor a,
       \qquad v=t-(a+g)uL_{\rm base} .
\end{equation}
Use $F_i$ from \eqref{eq:carry} at this $a,D_0$ with the fractional
part of $a$, identifying $x\in X$ with its ordinary rank. We first
fill $t-v$ positions of every table.
\begin{enumerate}
\item In the first set of layers allow all of $H_1$ and fix
$H_2=0$. Number the layers $1,\ldots,f+2$. For each $x\in X$
keep the first $F_i(x)$ layers, using every $Y,B$ coordinate
in each. The first $f-1$ layers are therefore complete.
\item In the second set fix $H_1=0$ and use all of $H_2$. Take
$g$ complete layers with $X,Y,B$ unrestricted.
\end{enumerate}
Each layer initially occupies its own row. They use distinct
rows even where the allowed column sets meet. Lemma~\ref{lem:carry}
gives exactly $(a+g)uL_{\rm base}=t-v$ points in each table, since the
mean over $X$ is $a$. In particular $v$ is an integer and
\begin{equation}\label{eq:tail}
                       0\le v<uL_{\rm base}/D_0
\end{equation}
by the rounding in \eqref{eq:layers}.

To see which partitions are needed, consider the right side of
\eqref{eq:rows} before any splitting, including all $q$ centers.
Every column set here contains the terminal plane as a complete
factor whenever it is nonempty. Remove the common orthogonal
factor of Section~\ref{sec:planes} and work on a simultaneous
eigenline. Let $\omega_1,\omega_2$ stand for the scalar complete sums on
$H_1,H_2$, so $\omega_j^2=u$. On $X\oplus Y$ the full $Y$ sum selects
one word $\lambda\in X$, by \eqref{eq:strip}. Thus at this line
$F_i(\lambda)$ first layers have the amplitude of a complete
first layer and the others have zero amplitude. Write $L_{\rm amp}$ for
the common amplitude on the complete $X,Y,B$ coordinates, so
$L_{\rm amp}^2=L_{\rm base}$. The nonzero amplitudes in the two sets of layers are
$L_{\rm amp}\omega_1$ and $L_{\rm amp}\omega_2$, and the subtracted center in \emph{each}
row is $p'L_{\rm amp}\omega_1\omega_2$. Expanding the squared differences and dividing
by $uL_{\rm base}$ gives
\begin{equation}\label{eq:cross}
        F_i(\lambda)+g-2p'\big(F_i(\lambda)\omega_2+g\omega_1\big)
                                                +q(p')^2u .
\end{equation}
A first layer contributes a cross term involving $H_2$.
Averaging \eqref{eq:cross} with weights $L_i/m$ replaces $F_i(\lambda)$
by $a$ up to rounding. Apart from this error, the part varying with
the eigenline is $-2p'[g(\omega_1-1)+a(\omega_2-1)]$. To cancel it
by \eqref{eq:adjust}, each factor must therefore use the layer count
of the other.

If $h>0$, apply Lemma~\ref{lem:adjust} to the complete first
layers on $H_1$ with $\gamma_1=up'g$ and to the second layers
on $H_2$ with $\gamma_2=up'a$. In a split use the same partition
at every $X,Y,B$ position. It follows from the squared factor
$L_{\rm base}$ that the changes in \eqref{eq:cross} are exactly in the
normalization of that lemma. In particular no choice depends on
the eigenline. If $h=0$ take no splits, since $\omega_1=\omega_2=1$.

We check that enough complete layers and rows are available.
When $h>0$,
\[
 \gamma_j\le \frac{A(A+2)}{2q},\qquad
               \min(f-1,g)\ge A/2-3/2.
\]
Indeed $up'=A/q$, $a\le A-g<A/2+1$ and $f=\floor A-g$.
For the last inequality distinguish $A-2g<1$, when $f=g$,
from $A-2g\ge1$, when $f=g+1$. For $h=1,2$ and
$12\le A<14$, $\gamma_j<1$, so four complete layers suffice per
side. In the other cases Lemma~\ref{lem:adjust} requires at most the
following numbers of complete layers.
\[
\begin{array}{ll}
 3\ceil{\gamma_j}+1
   \le4+3A(A+2)/512\le A/2-3/2,
                  & h=1,2,\quad14\le A\le48,\\
 2\ceil{\gamma_j/\rho_{\rm unit}}+1
   \le3+4A(A+2)/512\le A/2-3/2,
                  & h\ge3,\quad12\le A\le48 .
\end{array}
\]
The second line uses $\rho_{\rm unit}\ge1/2$. For both quadratic
inequalities it suffices by convexity to check the endpoints.

With three slots per layer and a separate final row,
$3(f+2+g)+1\le151<q$. For $h=0$ use one slot per layer,
giving $f+2+g+1\le q/2+3$. Check these capacities before use.

Assign slots in order to all first layers, then second layers,
then the final row. Within each set put the repeated units of
Lemma~\ref{lem:adjust} first in the order described there, then
the origin correction and then all remaining layers. For a
two-way split put the specified subset first and its complement
second. In the three-way partition put the two bit values in
order followed by the nonsources. Use only the first slot of
any unsplit layer. Thus the prescription also determines list
order when empty slots or partially filled layers occur.

In the weighted average of \eqref{eq:cross} with weights $L_i/m$,
Lemma~\ref{lem:carry} replaces $F_i(\lambda)$ by $a$ with error
$O(1/m)$, including in the cross term since
$p'\sqrt u=A/(q\sqrt u)$ is bounded. The partitions add
\[
                  2p'\big(g(\omega_1-1)+a(\omega_2-1)\big)+O(1/m)
\]
by \eqref{eq:adjust}. The sum after averaging and splitting is
therefore
\begin{equation}\label{eq:avg}
      (1-2p')(a+g)+q(p')^2u+O(1/m)
                   \le A(1-p')+O(1/m).
\end{equation}
We used $a+g\le A$, $1-2p'\ge0$ and $qp'u=A$. The same formula
holds with the empty operations when $h=0$.

\subsection{Completing and reading the lists}

In the dedicated final row use the suffix of the column space
of size $uL_{\rm base}/D_0=uD_0 b_*$. This is a power of four, includes
the terminal plane and fits in the column space. All earlier
column coordinates are zero there. Take the first $v$ points
and reserve the next, possible by \eqref{eq:tail}. This gives
exactly $t$ distinct points and a distinct reserve. As specified
above, use row order followed by plane order, and only then
translate by the symbol, including the reserve. At cyclic
difference zero, regardless of the type bits, use the first $t$
points in the plane order of all of $E$ and reserve the next.

Only for the norm estimate, omit the last $t\bmod4$ points
of each list, keeping the centers unchanged. At nonzero
differences these points all lie in the final row, since
$4\mid uL_{\rm base}/D_0$ and $aD_0$ is integral. Thus $v\bmod4=t\bmod4$.
The remaining part of that row is a union of whole cosets of the
terminal plane, as is the shortened prefix at difference zero.
The earlier partitions did not restrict this plane. Hence we
can remove the same orthogonal factor $O_{\rm end}$ from every weight,
including the centers, obtaining the commuting real symmetric
matrices needed for \eqref{eq:square}.

The retained prefix in the final row has length $v-(t\bmod4)$.
Its sum has norm at most $3\sqrt{uL_{\rm base}/D_0}$ by the prefix bound
in Section~\ref{sec:planes}. Previously that row had only its
center of norm $p'u\sqrt{L_{\rm base}}$. Its increase in the squared
norm on each line divided by $uL_{\rm base}$ is at most
\[
                  9/D_0+6p'\sqrt{u/D_0}=O(1/U).
\]
Use \eqref{eq:avg}, $m\asymp U$ and $A uL_{\rm base}=t$. By
\eqref{eq:rows} the average of the squared weights for the
shortened nonzero-difference lists, with weights $L_i/(mq)$
over $(i,\sigma)$, is bounded above in the positive semidefinite
order by
\[
                         t(1-p'+O(U^{-1}))\,\mathrm{Id}
\]
for the temporary center $p'T(E_0)$.
\pagebreak[2]

We must now replace $p'T(E_0)$ by $p_0T(E)$. If $S_0<S$ we
know $qp'4^w<48$. Stack the centered matrices vertically after
multiplying each by $\sqrt{L_i/(mq)}$. The square of the stack
norm is the norm of the weighted average of the transpose products.
The scalar weights sum to one, so the cost in stack norm of
changing the center is at most
\[
              p'\sqrt{S_0}+p_0\sqrt S\le2\sqrt{p't}
                                      =O(\sqrt t/U)
\]
by \eqref{eq:coset}. When $S_0=S$ the centers already agree.
Since $p'\ge p_0$, the shortened weights $C_{i,\sigma}$ with
the actual center, after removing $O_{\rm end}$, satisfy
\begin{equation}\label{eq:weights}
  \norm{\sum_i\frac{L_i}{mq}\sum_{\sigma=0}^{q-1} C_{i,\sigma}^2}
                              \le t(1-p_0+O(U^{-1})).
\end{equation}
At difference zero use the smallest suffix of size at least $t$.
Its size is less than $4t$, so the shortened prefix sum has norm
at most $6\sqrt t$. The actual center has norm $p_0\sqrt S\le
\sqrt t$. Hence $\norm{C_0}\le7\sqrt t$.

We can now apply Lemma~\ref{lem:square}. By \eqref{eq:weights} the
squared norm of the shortened array is at most
\[
           98t+8qm\,t(1-p_0+O(U^{-1}))
                        \le Tt(1-p_0+O(U^{-1})),
\]
since $T=8qm+2\asymp U$. The common orthogonal factor leaves the
norm unchanged. Restoring the at most three omitted points per
type pair costs at most $3T$ by the block norm bound. Since
$1-p_0\ge1/2$ and $\sqrt{T/t}=O(V_*^{-5})$ by
\eqref{eq:binchecks}, this proves \eqref{eq:arraybound} with the
actual lists and the actual center.

\smallskip
\noindent\textit{Local access to the lists.}\enspace
We can read any list entry without constructing the table.
Although $m,T$ can be exponential in $N$, there are only
$O(N)$ intervals in the partition following \eqref{eq:lengths}.
The two cyclic
coordinates determine the positive representative up to sign,
the interval, the offset and thus both words in \eqref{eq:words}.
For the negative orientation reverse just the words. The table
index, symbol and offset come from the positive representative.
At zero use the separate rule. The greedy subcollections and the
basic copies are read by scanning the short length list. The
capacity checks depend only on the dimensions, counts of layers
and these prescriptions. In particular the checks for all
indices follow from Lemma~\ref{lem:carry} and the bounds above.

At a selected index the number of row slots is the constant $q$.
In an ordinary first layer the restriction on $x$ uses only the
two cuts in \eqref{eq:carry}. A partitioned layer tests a point,
an axis with zero removed, or the initial string specifying a
first one and a single bit of the other word. Complements are
handled by subtraction. The final row and the zero-difference
list use plane prefixes. These are bounded numbers of digit
intervals and affine restrictions per slot. The deterministic
changes of basis between coordinate orders are binary linear.
Substitute the row translation in any additional affine equations,
and count in the order \emph{before} translation by
Section~\ref{sec:tools}. The same procedure accepts a further
prefix restriction in that order. It therefore gives ranks and
inversion, as well as the reserved next point in the designated
suffix or the zero-difference prefix. Every query uses the full
lists including the points temporarily omitted for the estimate.

This proves Lemma~\ref{lem:lists} and completes the construction
used in \eqref{eq:binfinal}.

\newpage
\section{The unified algorithm and its bit complexity}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Section~\ref{sec:rule}. For the smaller positive degree
$d$ the first construction uses \eqref{eq:orbit} and
\eqref{eq:shifts} with the replacement \eqref{eq:reflection}.
The second uses the whole matchings of Section~\ref{sec:binary}
with \eqref{eq:activate}. In either case we verified both row
bounds in Lemma~\ref{lem:repair}, giving a simple $d$-regular
graph on $n$ vertices. The zero and fallback cases give this
directly. Complementation when required gives degree $d_{\ad}$.
All choices are independent of the query, even those evaluated
only for a particular pair of cells.

\smallskip
\noindent\textit{Spectral bounds.}\enspace
Proposition~\ref{prop:small} gives \eqref{eq:small}.
For $1\le\beta\le N^{64}$ the cost of rounding up in
\eqref{eq:roundloss} is at most $1/\beta$, and
$1/\log n=O(N^{-1})=O(\beta^{-1/64})$.
For $\beta>N^{64}$ use \eqref{eq:binfinal} and
$1/U<2\beta^{-1/8192}$. This gives
\eqref{eq:global} with an absolute implied constant, absorbing
the finitely many smaller inputs. For a requested density in
$[\delta,1-\delta]$, the smaller degree gives
$\beta\asymp_\delta n$. On the nonconstant space complementation
sends each eigenvalue $\lambda$ to $-1-\lambda$, increasing the
norm by at most one. If $d_{\ad}=n-1-d$, then
\[
  d_{\ad}(1-d_{\ad}/n)-d(1-d/n)=1-(2d+1)/n .
\]
Both scales are comparable to $\sqrt n$ after taking square roots.
These changes preserve the claimed relative error in
\eqref{eq:dense} for the requested degree.

\smallskip
\noindent\textit{Bit complexity.}\enspace
We bound the cost of each query from scratch, including
initialization. The input parameters, endpoints and ranks
have $O(1+N)$ bits. All dimension tests,
floors and tie choices use integer operations. For example $w$
is obtained by comparing $2^{8192w}n$ with $d^2$, and the even
exponents in \eqref{eq:dimensions} can be found by doubling or
by stepping through the exponents. For $m$ use a ceiling division.
After an empty range or failed test the common fallback requires
only the circulant calculation of Lemma~\ref{lem:repair}.

In the first range, Lemma~\ref{lem:search} bounds even the
unsuccessful primality and power tests, and the first success
bounds the characteristic $p_1$. No search resumes on a later
failure. The other characteristics are fixed. All extension
degrees, including tower degrees over the prime field, are
$O(1+N)$. Thus the field algorithms in Section~\ref{sec:tools}
use polynomially many prime-field operations on polynomial-bit
integers. Multiplication and reduction in polynomial bases,
inversion by the Euclidean algorithm, trace by iterated Frobenius
and elimination for bases and affine systems all have polynomial
bit cost. The $k$ multipliers and the representative cylinders
are polynomial in number. The fiber size $D$ fixed before
\eqref{eq:primewindow} satisfies $D<16q_{\rm C}(k+1)$, so even
the $D^2$ tests on a pair of fibers cost polynomial time.

In the binary range the integers $m,T$ have $O(1+N)$ bits.
Enumerate the $O(1+N)$ length and interval records, computing
prefix lengths by addition and locating differences by comparison.
The $K_i$ in \eqref{eq:carry} are at most $m$. The fractions
there use denominator $D_0$, and the layer counts, correction
weights and greedy targets use ratios of integers of polynomial
bit length, including $m$ and $J-1$. In particular $b_1$ in
Lemma~\ref{lem:adjust} is bounded by the capacity checks. The
word construction takes at most a linear number of binary
coordinate operations on words of polynomial length per pair.
One need never generate the array of types, an entire table of
positions or any of the Fourier matrices. The spectral signs and
the displacements used in \eqref{eq:collision} occur only in the
proof.

\newpage
We turn to interval counts and ordered neighbor queries.
Block decomposition and repair have bounded depth. Each affine
count splits a bounded number of prefixes into polynomially many
systems of polynomial size, even with a digit fixed for inversion.
Thus successive digit choices take polynomial time. Each system
contributes zero or a power of the characteristic with exponent
at most the number of variables. All powers and dimensions used in the
integer formulas have polynomial bit length, as do products,
arithmetic progressions, quotient and remainder counts and sums
over the polynomially many pieces. The parameter formulas use
bounded nesting of rational operations or sums and products of
polynomially many polynomial-bit integers. Thus intermediate
numerators and denominators also have polynomial bit length.
No loop over the magnitude of a rank or group size is needed.

For two arbitrary half-open intervals use four prefix counts by
inclusion-exclusion. This counts ordered pairs even when the
intervals overlap. At complementation replace the answer by
\[
                |I||J|-|I\cap J|-e_A(I,J).
\]
Singleton pairs test adjacency. A row against $[0,y)$ counts
neighbors strictly before $y$. For $0\le j<d_{\ad}$ binary
search for the least $y$ with count greater than $j$ and return
$y-1$. Since the row is zero-one, the answers increase strictly
with $j$. At degree zero no rank is valid. These rules cover empty
intervals and the empty and complete graphs.

All calls refer to the same repaired and, if necessary,
complemented graph. Binary search adds $O(1+N)$ counts, even
charging initialization in full each time. This proves (iii)
with no advice, prior graph computation or randomness. Running
the sorted queries for all vertices costs
$O(n(1+d_{\ad})\poly(1+N))$ bit operations, including output.
\end{proof}

\section*{Statement on Contributions and AI Use}
The author initiated and coordinated the research presented in this paper. The mathematical discoveries, proofs, manuscript, and Lean formalization were produced by GPT 6.3 Astra. The author does not claim personal credit for the mathematical discoveries or proofs.

\paragraph{Formal verification.}
For any fixed choice of irreducible-polynomial algorithms meeting
the requirements of Section~\ref{sec:tools}, Lean~4.30.0 verifies the
prescribed order and degree and all query answers for the same
graph. It verifies Theorem~\ref{thm:main}(i), the implications
$\mathrm{(a)}\Rightarrow\mathrm{(b)}\Rightarrow
\mathrm{(c)}\Leftrightarrow\mathrm{(d)}$ in
Theorem~\ref{thm:sparse} and Corollary~\ref{cor:moments} without
additional mathematical hypotheses. At densities bounded away
from zero and one the construction eventually uses only the
binary branch. For the scalar orbits the sole external mathematical
hypothesis is Thorner and Zaman's short-interval estimate for primes
congruent to one~\cite[Section~1.1]{TZ}.
From this assumption Lean derives
Lemma~\ref{lem:prime} and hence Theorem~\ref{thm:main}(ii),
$\mathrm{(d)}\Rightarrow\mathrm{(a)}$ in Theorem~\ref{thm:sparse}
and the uniform bound on the initialization search in
Theorem~\ref{thm:main}(iii).

The Lean proof of Section~\ref{sec:array} uses real cyclic shift
matrices for cancellation and a scalar quadratic inequality on
each common eigenline to restore the center. Lean checks the
deterministic choices and bounds search work (including failed
trials), read counts and key bit lengths. The written proof in
Section~\ref{sec:assembly} combines these bounds with standard costs
for arithmetic, field construction and elimination to obtain the
worst-case bit time. Lean verifies \eqref{eq:energy-asymptotic},
Nikiforov's Conjectures~3--5 and our answer to Question~14
without extra hypotheses. It separately derives Conjectures~3
and~4 from Conjecture~5 as in Appendix~\ref{sec:energy}, including
\eqref{eq:energy-four} for bounded $n-d$.

The Lean certificate is at \url{https://github.com/Yazum/spectrally-flat}.

\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
Chuandong Xu, Xidian University
(\href{mailto:xuchuandong@xidian.edu.cn}{\texttt{xuchuandong@xidian.edu.cn}})
\end{minipage}

\clearpage
\appendix
\makeatletter
\let\saved@seccntformat\@seccntformat
\renewcommand{\@seccntformat}[1]{Appendix~\thesection\quad}
\makeatother
\section{Energy at prescribed order and degree}\label{sec:energy}
\makeatletter
\let\@seccntformat\saved@seccntformat
\makeatother

We prove the energy bounds of Section~\ref{sec:moments}, including
the implication from Conjecture~5 to Conjecture~4 asserted by
Nikiforov~\cite{Nik}. We use his regularization argument at fixed
density, disjoint unions at low densities and a separate construction
for bounded complement degree.

\subsection{Fixed interior densities}

If $d/n\to c\in(0,1)$, Corollary~\ref{cor:moments} gives
$M(n,d)\sim\sqrt{nd(n-d)}$. For $c\le1/2$ assume only Conjecture~5.
Using errors $1/j$ beyond successively increasing thresholds, take
graphs on $n$ vertices with $m\le cn^2/2$ edges and energy at least
$(1-o(1))n^{3/2}\sqrt{c(1-c)}$. No regularity is assumed. Put
$p=2m/n^2$ and $\rho=\lambda_1/n$. As in the proof of \eqref{eq:energy},
\[
             c(1-c)-o(1)\le p-\rho^2\le p(1-p).
\]
Indeed, $\rho\ge p$ and the contribution of $\lambda_1$ to the
energy divided by $n^{3/2}$ is $o(1)$. Hence $p,\rho\to c$. The
degrees $d_i$ satisfy $\sum d_i^2=\norm{A\one}^2\le n^3\rho^2$,
so $\sum(d_i-d)^2=o(n^3)$ and $\sum|d_i-d|=o(n^2)$.

Change $o(n^2)$ edges to reach $nd/2$ edges. The degree deviation
remains $o(n^2)$. Apply Nikiforov's regularization~\cite[Theorem~R]{Nik}.
Indeed, if $\deg x>d>\deg y$, move $xz$ to $yz$ for a neighbor
$z\ne y$ of $x$ not adjacent to $y$, which exists by the degree
difference. Each move reduces the deviation by two. All edits
together cost $o(n^{3/2})$ in energy by the Frobenius bound
\cite[Propositions~7 and~8]{Nik}. For $c>1/2$ use degree $n-1-d$
and take the complement at cost at most $2n-2$ as shown below.

\subsection{When both degrees tend to infinity}

We claim that along every sequence of admissible pairs
\begin{equation}\label{eq:energy-asymptotic}
 M(n,d)=(1+o(1))\sqrt{nd(n-d)}
          \qquad\text{if }\min\{d,n-d\}\to\infty .
\end{equation}
By Cauchy--Schwarz and \eqref{eq:rms},
$M(n,d)\le d+\sqrt{(n-1)d(n-d)}$.
The first term is negligible since $d/\sqrt{nd(n-d)}\le1/\sqrt{n-d}$.
For the lower bound we may suppose $d/n$ converges, since every
subsequence has a further subsequence with this property.
The preceding argument settles limits in $(0,1)$.

Suppose $d=o(n)$. We use dense graphs on blocks whose orders we
can prescribe. Fix $0<c<1/2$ and divide the vertices into
$b=\floor{cn/d}$ parts as equal as possible. For odd $d$, first
pair the vertices ($n$ is even) and divide the pairs in this way.
Then $n_i d$ is even for each part size $n_i$. Since $b\sim cn/d\to\infty$,
we have $n_i=n/b+O(1)\sim d/c$ uniformly in $i$. In particular,
$n_i>d$ eventually and all the densities $d/n_i$ lie in $[c/2,1-c/2]$.
On each part take an energy maximizer $F_i$ of degree $d$.
The fixed-density estimate holds uniformly in $i$, since even along
a choice of parts of largest relative error we have $n_i\to\infty$
and $d/n_i\to c$. Energy adds on disjoint unions, so
\[
 M(n,d)\ge\sum_{i=1}^b\calE(F_i)
   =(1+o(1))\sum_{i=1}^b n_i\sqrt{d(1-d/n_i)}
   =\big(\sqrt{1-c}+o(1)\big)n\sqrt d .
\]
Thus $\liminf M(n,d)/(n\sqrt d)\ge\sqrt{1-c}$. Let $c\downarrow0$
and use $n\sqrt d\sim\sqrt{nd(n-d)}$.

The union need not equal $G_{n,d}$ of Theorem~\ref{thm:main}.
Each part supplies a copy of the eigenvalue $d$. The $b-1$ extra
copies force $\lambda_*=d$ but add only $(b-1)d=O(n)$ to the energy.
This explains why the obstruction in Theorem~\ref{thm:sparse}
disappears for energy.

If $d/n\to1$, then $r=n-1-d\to\infty$, $r=o(n)$ and $nr$ is even.
The adjacency matrices of a graph and its complement sum to
$\J-\mathrm{Id}$, of nuclear norm $2n-2$. By the reverse triangle
inequality, complementation changes energy by at most
$2n-2$~\cite[Proposition~10]{Nik}. Complementing an $r$-regular
maximizer and using the sparse case gives
\[
 M(n,d)\ge M(n,r)-(2n-2)\sim n\sqrt r\sim\sqrt{nd(n-d)} .
\]

In particular, we obtain the full assertion of~\cite[Conjecture~3]{Nik}.
For every $\eps>0$ there exist $0<\delta<1$ and an integer $k_0$
such that $M(n,d)\ge(1-\eps)n\sqrt d$ for all positive integers
$n,d$ with $nd$ even and $k_0<d<\delta n$. Otherwise, for some
fixed $\eps>0$, taking $\delta=1/j$ and $k_0=j$ for $j\ge2$ gives
counterexamples with $d\to\infty$ and $d=o(n)$, contradicting
the sparse case above.

Nikiforov's Conjecture~4~\cite{Nik} asks whether, for every $\eps>0$,
all sufficiently large $n$ and every $\sqrt n<d<n$ with $nd$ even,
\begin{equation}\label{eq:energy-four}
                 M(n,d)\ge(1-\eps)\sqrt{nd(n-d)} .
\end{equation}
Equation~\eqref{eq:energy-asymptotic} proves this when $n-d\to\infty$.
For bounded $n-d$ the error $2n-2$ is of the same order as the target,
so we use the exact spectrum of the complement below. The distinction
between the lower bound and the asymptotic formula matters here.
For $d=n-1$ the energy is $2n-2$ whereas $\sqrt{nd(n-d)}\sim n$.

\subsection{Energy near the complete graph}\label{sec:near-complete}

For fixed $r=n-1-d$ we need just one finite graph, whose order
we may choose. For a graph $H$ on $v$ vertices put
\[
      \Phi(H)=\frac{1}{v}\norm{\mathrm{Id}+A_H}_*,
\]
where $\norm{\cdot}_*$ is the nuclear norm. For $r$-regular $H$,
$A_{\overline H}=\J-(\mathrm{Id}+A_H)$. This replaces $r+1$ on constants
by $v-r-1$ and negates the eigenvalues on their orthogonal complement. Hence
\[
      \calE(\overline H)=v(1+\Phi(H))-2(r+1).
\]
Thus it suffices to construct, for each integer $r\ge0$, a finite
simple $r$-regular graph $H$ with
\begin{equation}\label{eq:shifted}
                    \Phi(H)\ge\sqrt{r+1}-1 .
\end{equation}
Take $\floor{(n-r-1)/v}$ disjoint copies, leaving $r<m\le r+v$
vertices. Since $nr$ and $vr$ are even, so is $mr$. On these $m$
vertices use the cyclic offsets $\pm1,\ldots,\pm\floor{r/2}$, adding
$m/2$ for odd $r$. The nuclear norm adds on blocks. Taking the
complement of the entire union gives energy at least
$n+(n-m)(\sqrt{r+1}-1)-2(r+1)=n\sqrt{r+1}-O_r(1)$.
This suffices since $\sqrt{nd(n-d)}\le n\sqrt{r+1}$.
Any sequence violating \eqref{eq:energy-four} for fixed $\eps$ as
$n\to\infty$ has a subsequence with $r$ fixed or tending to infinity,
so the two cases exhaust the conjecture.

If $B$ is the square biadjacency matrix of a bipartite graph,
$\Phi$ is the mean of $\max(1,\sigma)$ over the singular values
$\sigma$ of $B$, since the adjacency eigenvalues occur in pairs $\pm\sigma$.
Thus $\Phi\ge1$, enough for $r\le3$ (use $K_{r,r}$ for $r>0$
and two isolated vertices for $r=0$). For larger $r$, relative error
$o(1)$ as $r\to\infty$ would not give the additive accuracy needed
in \eqref{eq:shifted}. We first realize certain degrees exactly.

\newpage
\noindent\textit{Signing a cube with short labels.}\enspace
Let $q=2^b$ and $1\le s\le q/2$. We seek an $sq$-regular bipartite graph
in which at least a fraction $1-1/q$ of the singular values of the
biadjacency matrix equal $\sqrt{sq}$. We start with a signing of the
$s$-cube whose signed adjacency matrix squares to $s\,\mathrm{Id}$.
Such a signing appears explicitly in Huang~\cite[Lemma~2.2]{Huang}
and also follows from the earlier block construction of Ahmadi
et~al.~\cite[proof of Theorem~6.7]{Ahmadi}.
Here each sign must also come from pairing two vertex labels of at
most $b$ bits. We can then encode each label by one field element and
realize the signing on all nonzero frequencies at once.

Take $t=\floor{b/2}$, so $s\le q/2\le4^t$.
On $\F_2^{2t}$ take the alternating form $[\, ,\,]$ given by
the sum of the determinants on the successive pairs of bits.
We label the vertices of the $4^t$-cube by vectors $c(x)$ so
that for every square $xyx'y'$ in cyclic order,
\[
                 [c(x)+c(x'),c(y)+c(y')]=1.
\]
We may then restrict to any $s$-dimensional face. For $t=0$ use
the empty label. Otherwise split the coordinates into four equal
blocks indexed by $u\in\F_2^2$. The first $2t-2$ bits are the sum
of the four labels obtained inductively on the blocks. Let $z$ be the
sum of the indices of the blocks of odd weight. Append $z$ at vertices
of even weight and $Tz$ at vertices of odd weight, where $T$ is linear
and cycles the three nonzero vectors of $\F_2^2$.

If both coordinates of a square vary in one block, the last two
bits agree at opposite corners and induction applies. For distinct
blocks $u,w$, each diagonal sum in the first $2t-2$ bits includes
the old and new labels of both changed blocks, and the other labels
cancel. The two sums therefore agree and pair to zero. The last two bits give $u+w$ and $T(u+w)$, of determinant
one. This proves the claim. Assign the sign $(-1)^{[c(x),c(y)]}$
to each edge $xy$. The product around every square is $-1$, so
the signs of the two walks of length two between vertices at
distance two cancel.
Taking the even vertices as rows and the odd vertices as columns,
we get a signed biadjacency matrix $W$ with
$WW^\top=s\,\mathrm{Id}$.

\smallskip
\noindent\textit{Removing the signs.}\enspace
Swap the two bits of each pair on the column side and pad all labels
with zeros to $b$ bits. In trace-dual bases of $\F_q$ this gives
$a_i,b_j\in\F_q$ with
$W_{ij}=\chi(a_i b_j)$ on its support, where
$\chi(u)=(-1)^{\tr_{\F_q/\F_2}(u)}$. On each such $ij$ join
$(i,x,u)$ to $(j,y,v)$ over $\F_q$ when
\[
                 u+v=xy+(b_jx)^2+(a_i y)^2 .
\]
For each neighbor $j$ of $i$ and each $y$, the value of $v$ is
unique, and likewise with the two sides interchanged. Thus the
simple bipartite graph $F$ has degree $sq$. Fourier transform in
$u,v$. For fixed $i,j,x,y$ the map from $u$ to $v$ is a translation,
so on the character $\chi(\lambda u)$ it acts by the character
of the translation vector. At frequency $\lambda=\eta^2\ne0$,
put $X=\eta x$, $Y=\eta y$. Since $\chi(z^2)=\chi(z)$, the entry is
\[
 \chi\big(\lambda(xy+(b_jx)^2+(a_i y)^2)\big)
      =W_{ij}\,\chi\big((X+a_i)(Y+b_j)\big).
\]
Translating $X$ by $a_i$ in row group $i$ and $Y$ by $b_j$ in
column group $j$ permutes rows and columns independently. The block
becomes $W\otimes(\chi(XY))_{X,Y\in\F_q}$. The second factor times its
transpose is $q\,\mathrm{Id}$ by character orthogonality. Thus every
singular value in a nonzero frequency block is $\sqrt{sq}$. All $q$
blocks have order $2^{s-1}q$, giving the required fraction $1-1/q$.

\newpage
\noindent\textit{Adjusting the degree.}\enspace
For $r\ge4$ choose the power of two $q$ with $q^2/8\le r<q^2/2$.
We will either delete perfect matchings or increase the degree by
a tensor construction. To balance the two errors, round $r/q$
to the integer $s$ for which
\[
             r=sq+h,\qquad -3q/8<h\le5q/8 .
\]
Then $q/8\le s\le q/2$ (for $q=4$, $s=1$ or $2$).
Put $a=\sqrt{sq}$. We obtain an $r$-regular graph $H$ with
\begin{equation}\label{eq:degree-shift}
 \Phi(H)\ \ge\ (1-1/q)(a+\gamma h/a)+1/q,\qquad
       \gamma=\begin{cases}1,&h<0,\\ 1/5,&h\ge0.\end{cases}
\end{equation}
For $h=0$ take $F$. For $h<0$ decompose $F$ into perfect matchings
by Hall's theorem and retain a uniformly chosen set of $r$ matchings
to obtain $H$. The mean adjacency matrix is $\mathbb E A_H=(r/a^2)A_F$.
On the $\pm a$ eigenspaces of $A_F$ this matrix has eigenvalues $\pm r/a$.
Adding the identity gives a contribution of at least $2r/a$ per
such pair to the nuclear norm and at least two per remaining pair.
By convexity of the nuclear norm,
\[
 \mathbb E\Phi(H)\ge
 \frac{\norm{\mathrm{Id}+\mathbb E A_H}_*}{|V(F)|}
 \ge (1-1/q)\frac{r}{a}+\frac1q .
\]
Since $r/a=a+h/a$, some choice satisfies \eqref{eq:degree-shift}.

For $h>0$ take two distinct copies of $V(F)\times\{1,\ldots,4h\}$
as the sides of a bipartite graph $H$ with biadjacency matrix
\[
           A_F\otimes \mathrm{Id}_{4h}
             +\mathrm{Id}_{|V(F)|}\otimes P\otimes\J_h ,
\]
where $P$ cyclically permutes four coordinates. The supports are
disjoint since $A_F$ has zero diagonal. The row and column sums are
$r$. This biadjacency matrix is normal. In an orthonormal tensor
eigenbasis each eigenvalue $\theta$ of $A_F$ yields $4h-4$ copies
of $\theta$ and the four values $\theta+h\zeta$ with $\zeta^4=1$.
Their moduli are its singular values $\sigma$, giving the real
adjacency eigenvalues $\pm\sigma$ of $H$. For $|\theta|=a$ the four
exceptional moduli sum to
$2\max(a,h)+2\sqrt{a^2+h^2}$. The mean of all $4h$ moduli is
\[
          a+\frac{\sqrt{1+z^2}+\max(1,z)-2}{2z}
                 \ \ge\ a+\frac{z}{5},\qquad z=h/a\le 5\sqrt8/8<2 .
\]
For $0<z\le1$ the increment is $z/(2(\sqrt{1+z^2}+1))\ge z/5$.
For $1\le z\le2$
use $\sqrt{1+z^2}\ge(1+z)/\sqrt2$ and the concavity of
$(1+z)/\sqrt2+z-2-2z^2/5$, positive at both endpoints. At least a
fraction $1-1/q$ of the eigenvalues of $A_F$ have modulus $a$,
and for the rest we use $\max(1,\sigma)\ge1$. This proves~\eqref{eq:degree-shift}.

Finally put $x=q/a\in[\sqrt2,\sqrt8]$. Using
$\sqrt{r+1}\le a+(h+1)/(2a)$, we get
\[
 \sqrt{r+1}-\Phi(H)
 \le \frac{a-1}{q}+\frac{1/2+(1/2-\gamma+\gamma/q)h}{a}
 \le \frac1x+\frac{3x}{16}+\frac{5x/8-1}{q}.
\]
Indeed, for $h<0$ the term involving $h$ in the numerator is
at most $(1/2-1/q)3q/8$, and for $h\ge0$ it is at most
$(3/10+1/(5q))5q/8=3q/16+1/8$. The last expression in the
display is convex in $x$.
At $\sqrt2$ it is at most $11\sqrt2/16$. At $\sqrt8$ for $q\ge8$
it is at most $25\sqrt2/32-1/8$. For $q=4$ we have $x\le2$ and
the value at $2$ is $15/16$. All bounds are less than one, proving \eqref{eq:shifted} and hence \eqref{eq:energy-four}.


\begin{thebibliography}{99}
\setlength{\itemsep}{1pt}

\bibitem{Ahmadi}
B.~Ahmadi, F.~Alinaghipour, M.~S. Cavers, S.~Fallat, K.~Meagher and
S.~Nasserasr,
\href{https://doi.org/10.13001/1081-3810.1679}{Minimum number of
distinct eigenvalues of graphs},
\emph{Electron. J. Linear Algebra} \textbf{26} (2013), 673--691.

\bibitem{AS}
R.~W. Ahrens and G.~Szekeres,
\href{https://doi.org/10.1017/S144678870000776X}{On a combinatorial
generalization of 27 lines associated with a cubic surface},
\emph{J. Austral. Math. Soc.} \textbf{10} (1969), no.~3--4, 485--492.

\bibitem{Alon}
N.~Alon,
\href{https://doi.org/10.1007/s00493-020-4429-x}{Explicit expanders
of every degree and size},
\emph{Combinatorica} \textbf{41} (2021), no.~4, 447--463.

\bibitem{Bal}
R.~Balakrishnan,
\href{https://doi.org/10.1016/j.laa.2004.02.038}{The energy of a graph},
\emph{Linear Algebra Appl.} \textbf{387} (2004), 287--295.

\bibitem{BGSY}
A.~E. Brouwer, S.~Goryainov, L.~Shalaginov and C.~H. Yip,
\href{https://doi.org/10.1007/s10623-026-01850-w}{Cliques in Paley
graphs of square order and in Peisert graphs},
\emph{Des. Codes Cryptogr.} \textbf{94} (2026), no.~5, Paper No.~101.

\bibitem{BH}
A.~E. Brouwer and W.~H. Haemers,
\href{https://doi.org/10.1007/978-1-4614-1939-6}{\emph{Spectra of Graphs}},
Springer, 2012.

\bibitem{CLL}
S.~M. Cioab\u{a}, F.~Lazebnik and W.~Li,
\href{https://doi.org/10.1016/j.jctb.2014.02.008}{On the spectrum
of Wenger graphs},
\emph{J. Combin. Theory Ser. B} \textbf{107} (2014), 132--139.

\bibitem{Craigen}
R.~Craigen,
\href{https://doi.org/10.1016/0097-3165(95)90002-0}{Signed groups,
sequences, and the asymptotic existence of Hadamard matrices},
\emph{J. Combin. Theory Ser. A} \textbf{71} (1995), no.~2, 241--254.

\bibitem{vDHK}
E.~R. van Dam, W.~H. Haemers and J.~H. Koolen,
\href{https://doi.org/10.1016/j.jctb.2014.02.007}{Regular graphs
with maximal energy per vertex},
\emph{J. Combin. Theory Ser. B} \textbf{107} (2014), 123--131.

\bibitem{DJ}
J.~A. Davis and J.~Jedwab,
\href{https://doi.org/10.1109/18.796380}{Peak-to-mean power control
in OFDM, Golay complementary sequences, and Reed--Muller codes},
\emph{IEEE Trans. Inform. Theory} \textbf{45} (1999), no.~7, 2397--2417.

\bibitem{DuJ}
C.~Du and Y.~Jiang,
\href{https://arxiv.org/abs/2401.15381v1}{Golay complementary
sequences of arbitrary length and asymptotic existence of
Hadamard matrices}, arXiv:2401.15381v1 (2024).

\bibitem{FJ}
F.~Fiedler and J.~Jedwab,
\href{https://doi.org/10.1109/TIT.2006.880024}{How do more Golay
sequences arise?}
\emph{IEEE Trans. Inform. Theory} \textbf{52} (2006), no.~9, 4261--4266.

\bibitem{Fur}
Z.~F\"uredi,
\href{https://doi.org/10.1006/jcta.1996.0067}{New asymptotics
for bipartite Tur\'an numbers},
\emph{J. Combin. Theory Ser. A} \textbf{75} (1996), no.~1, 141--144.

\bibitem{Godsil}
C.~D. Godsil,
\href{https://doi.org/10.2969/aspm/02410137}{Covers of complete graphs},
in \emph{Progress in Algebraic Combinatorics},
Adv. Stud. Pure Math. \textbf{24} (1996), 137--163.

\bibitem{HX}
W.~H. Haemers and Q.~Xiang,
\href{https://doi.org/10.1016/j.ejc.2009.07.009}{Strongly regular
graphs with parameters $(4m^4,\allowbreak{2m^4+m^2},\allowbreak{m^4+m^2},\allowbreak{m^4+m^2})$ exist for all $m>1$},
\emph{European J. Combin.} \textbf{31} (2010), no.~6, 1553--1559.

\bibitem{He}
Y.~He,
\href{https://doi.org/10.1007/s00220-024-05063-x}{Spectral gap and
edge universality of dense random regular graphs},
\emph{Comm. Math. Phys.} \textbf{405} (2024), no.~8, Paper No.~181.

\bibitem{Huang}
H.~Huang,
\href{https://doi.org/10.4007/annals.2019.190.3.6}{Induced subgraphs
of hypercubes and a proof of the Sensitivity Conjecture},
\emph{Ann. of Math.} (2) \textbf{190} (2019), no.~3, 949--955.

\bibitem{Ihr}
F.~Ihringer,
\href{https://doi.org/10.1016/j.disc.2022.113299}{Approximately
strongly regular graphs},
\emph{Discrete Math.} \textbf{346} (2023), no.~3, 113299.

\bibitem{KM}
J.~H. Koolen and V.~Moulton,
\href{https://doi.org/10.1006/aama.2000.0705}{Maximal energy graphs},
\emph{Adv. Appl. Math.} \textbf{26} (2001), no.~1, 47--52.

\bibitem{LLS}
X.~Li, Y.~Li and Y.~Shi,
\href{https://doi.org/10.1016/j.laa.2009.10.023}{Note on the energy
of regular graphs},
\emph{Linear Algebra Appl.} \textbf{432} (2010), no.~5, 1144--1146.

\bibitem{Mathon}
R.~Mathon, 3-class association schemes,
in \emph{Proceedings of the Conference on Algebraic Aspects of Combinatorics}
(Toronto, 1975), Congr. Numer. \textbf{13}, Utilitas Math., Winnipeg,
1975, 123--155.

\bibitem{Mors}
M.~M\"ors,
\href{https://doi.org/10.1016/0097-3165(81)90008-X}{A new result
on the problem of Zarankiewicz},
\emph{J. Combin. Theory Ser. A} \textbf{31} (1981), no.~2, 126--130.

\bibitem{Nagy}
Z.~L. Nagy,
\href{https://doi.org/10.1016/j.ejc.2018.07.015}{Supersaturation
of $C_4$: From Zarankiewicz towards Erd\H{o}s--Simonovits--Sidorenko},
\emph{European J. Combin.} \textbf{75} (2019), 19--31.

\bibitem{NikMax}
V.~Nikiforov,
\href{https://doi.org/10.1016/j.jmaa.2006.03.089}{Graphs and matrices
with maximal energy},
\emph{J. Math. Anal. Appl.} \textbf{327} (2007), no.~1, 735--738.

\bibitem{Nik}
V.~Nikiforov,
\href{https://doi.org/10.1016/j.laa.2016.07.007}{Remarks on the energy
of regular graphs},
\emph{Linear Algebra Appl.} \textbf{508} (2016), 133--145.

\bibitem{Peisert}
W.~Peisert,
\href{https://doi.org/10.1006/jabr.2000.8714}{All self-complementary
symmetric graphs},
\emph{J. Algebra} \textbf{240} (2001), no.~1, 209--229.

\bibitem{Sarid}
A.~Sarid,
\href{https://doi.org/10.1002/rsa.21150}{The spectral gap of random
regular graphs},
\emph{Random Structures Algorithms} \textbf{63} (2023), no.~2, 557--587.

\bibitem{Shoup}
V.~Shoup,
\href{https://doi.org/10.1090/S0025-5718-1990-0993933-0}{New algorithms
for finding irreducible polynomials over finite fields},
\emph{Math. Comp.} \textbf{54} (1990), no.~189, 435--447.

\bibitem{Sol}
J.~Solymosi,
\href{https://doi.org/10.1007/978-3-540-85221-6_17}{Incidences
and the spectra of graphs}, in \emph{Building Bridges},
Bolyai Soc. Math. Stud. \textbf{19}, Springer, 2008, 499--513.

\bibitem{TW}
Z.~Tang and Z.-X.~Wan,
\href{https://doi.org/10.1016/j.ejc.2004.08.002}{Symplectic graphs and
their automorphisms},
\emph{European J. Combin.} \textbf{27} (2006), no.~1, 38--50.

\bibitem{TZ}
J.~Thorner and A.~Zaman,
\href{https://doi.org/10.1007/s00209-023-03414-3}{Refinements
to the prime number theorem for arithmetic progressions},
\emph{Math. Z.} \textbf{306} (2024), no.~3, Paper No.~54.

\end{thebibliography}
\end{document}